\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
 \newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{quotedbase}[theorem]{Theorem}
\newenvironment{quoted}[1][]{\def\PFqnote{#1}\ifx\PFqnote\empty\def\PFqnote{quoted}\else
  \def\PFqnote{#1; quoted}\fi\begin{quotedbase}[\PFqnote]}{\end{quotedbase}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\usepackage{leannote}
\newcommand*\leanrepourl{}
\newcommand*\leancommit{}
\makeatletter
\newcommand\leanref[3]{\ifx\leanrepourl\@empty\leandecl{#3}\else
  \href{\leanrepourl/blob/\leancommit/#1\#L#2}{\leandecl{#3}}\fi}
\makeatother
\usepackage[titles]{tocloft}

\newcommand{\leanrepo}{\href{https://github.com/macgregor-sudo/cartan-cubic-rigidity}{\nolinkurl{github.com/macgregor-sudo/cartan-cubic-rigidity}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
               \newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\E}{\mathbb{E}}               \newcommand{\Sn}{S^{n-1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Cn}{\mathcal{C}_n}           \newcommand{\On}{\mathcal{O}_n}            \providecommand{\op}{\mathrm{op}} \newcommand{\Hess}{\operatorname{Hess}}
\providecommand{\op}{\mathrm{op}}
 \usepackage{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\hypersetup{pdftitle={On Chebyshev's problem and the rigidity of Cartan's cubics},pdfauthor={Robert R. MacGregor}}
\usepackage{etoolbox}
\makeatletter
\newcommand{\PFbib@printsetup}{\let\PFbib@orig\bibitem
  \def\bibitem##1{\def\PFbib@key{##1}\PFbib@put}\long\def\PFbib@put##1\par{\expandafter\PFbib@orig\expandafter{\PFbib@key}##1\unskip.\par}}
\AtBeginEnvironment{thebibliography}{\PFbib@printsetup}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{\PackageWarning{PFcite}{References heading not patched}}
\makeatother

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v2\enspace$\cdot$\enspace 24 December 2026\par}
\vspace{0.9in}

{\Large On Chebyshev's problem\\[0.25ex] and the rigidity of Cartan's cubics\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
A cubic interaction of $n\ge3$ real scalar fields is given by a nonzero symmetric trilinear form $T$. Averaging the energy $V_T(x)=\tfrac18\|T(x,x,\cdot)\|^2$ over the unit sphere gives a lower bound $B=\|T\|_F^2/[4n(n+2)]$ on its peak. For harmonic cubics this is Tkachev's bound. Equality holds exactly for Cartan's cubics, in dimensions $5,8,14,26$. What if the energy comes close to the bound in every direction? If $\delta=\max_{\|x\|=1}|V_T(x)/B-1|\le1/100$, some Cartan cubic $C$ of the same Frobenius norm satisfies $\|T-C\|_F\le13\delta\|T\|_F$. Outside those four dimensions $\delta\ge1/14$. Only for $n=3$ is this sharp, and there the inequality follows from the norm bound of Agrachev, Kozhasov and Uschmajew. The Chebyshev cubic $s^3-3s(x^2+y^2)$ has energy $15B/14$ throughout the unit sphere.

\vspace{0.3in}
\coverhead{AI Statement}
The text and mathematics were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.3, Sol~6.2) and Gemini~4 (Carbon, Neon). Every theorem, proposition, lemma and corollary except Adams's theorem has a Lean counterpart. Theorem~\ref{thm:setup:cartan} takes a different form in Lean and Theorem~\ref{thm:tolerant} is formalized in part (Appendix~\ref{app:formalization}).
\emph{Except for this sentence, all content herein was generated by AI and has not been understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}
\leannoteexplain{Margin notes name the Lean declarations that prove the adjacent statement and say where the formal route or scope differs; Appendix~\ref{app:formalization} explains them.}A cubic interaction of $n$ real scalar fields is given by a symmetric trilinear form $T$ on $\R^n$.
The Euclidean metric defines the vector $T(x,x)$ by
$\ip{T(x,x)}{y}=T(x,x,y)$, and similarly $T(x,y)$. The associated quartic energy is
\[
 V_T(x)=\tfrac18\norm{T(x,x)}^2 .
\]
The coupling strength $\norm{T}_F^2$ is the sum of the squared entries over all ordered triples.
In the model of Section~\ref{sec:setup:flow} it is proportional to
the trace of the one-loop anomalous dimension matrix.

At fixed strength the problem is to minimize the peak energy, the maximum of $V_T$ on the unit sphere.
Tkachev's spherical analogue of Chebyshev's problem of least deviation
asks for the least uniform norm of a nonzero harmonic cubic $f$
($\Delta f=0$) at fixed spherical mean square. The squared uniform norm
is at least $(n+4)/3$ times that mean square
\cite[(1.2)--(1.3), Theorem~4.1]{Tkachev2026}. Equality singles out Cartan's
cubics and, in two variables, $\operatorname{Re}z^3$.
On the traceless Hermitian $3\times3$ matrices $\Theta$ over $\R$, $\C$, $\HH$ or $\OO$, in orthonormal coordinates,
Cartan's cubics are the nonzero multiples of $\tr(\Theta^{\circ3})$, the trace of the cube of $\Theta$ in the sense of Definition~\ref{def:cone}.

Here the strength is fixed even for cubics with nonzero Laplacian.
Averaging bounds the peak from below. Equality requires constant energy
on the sphere, but constant energy alone does not suffice. For $x=(s,y)\in\R\oplus\R^{n-1}$, the Chebyshev form
\[
 f_T(x)=T(x,x,x)=s^3-3s\abs{y}^2
\]
has $8V_T(x)=\norm{x}^4$ in every dimension. For $n\ge3$ its trace
vector $h(T)=\sum_i T(e_i,e_i)$ is nonzero. This raises its constant
energy above the averaging bound by a fraction $(n-2)^2/[2(3n-2)]$,
exactly $1/14$ at $n=3$ (Example~\ref{ex:reducible}).
On harmonic cubics, the peak bound in Theorem~\ref{thm:A} is Tkachev's
\cite[Theorem~4.1 and (6.7)]{Tkachev2026}.
The peak of $8V_T$ equals the squared uniform norm of $f_T$ by Banach's theorem, and for harmonic cubics the spherical mean square is proportional to the strength (Remark~\ref{rem:banach}).
Tkachev observed that without harmonicity the two normalizations differ on the trace part, determined by $h(T)$, and that using the Frobenius norm gives the best rank-one approximation ratio problem of Agrachev, Kozhasov and Uschmajew
\cite[\S1.2, Remark~6.4, (6.7)]{Tkachev2026}.
The trace term in Lemma~\ref{lem:mean} extends his bound to all symmetric cubics.

Which dimensions admit equality? How closely does near equality in every direction determine the interaction?
For $T\ne0$ write the averaging bound on $8V_T$ and the largest relative deviation on either side of it as
\[
 r_T=\frac{2\|T\|_F^2}{n(n+2)},\qquad
 \delta(T)=\max_{\|x\|=1}\left|\frac{8V_T(x)}{r_T}-1\right|.
\]

\leannote{route}{\leandecl{Challenge.CartanRigidity.theorem_A}, compared (stated in a separate file and proved in exactly that form), with $c=1/100$ and a minimizer in each dimension $n\ge3$ other than $5,8,14,26$. The step of Lemma~\ref{lem:product} that finds the dimension uses the elementary matrix argument of Appendix~\ref{app:formalization}, not Adams's theorem.}
\begin{introtheorem}\label{thm:A}
Let $n\ge3$, let $T\ne0$ be a symmetric trilinear form on $\R^n$, and let $\Cn$ be the cone of Cartan cubics \textup{(}Definition~\ref{def:cone}\textup{)}, which is $\{0\}$ unless $n\in\{5,8,14,26\}$, and write $\dist_F(T,S)=\inf_{S'\in S}\norm{T-S'}_F$. Then
\begin{equation}\label{eq:A:floor}
  \max_{\abs{x}=1}\norm{T(x,x)}^2\;\ge\;\frac{2\,\norm{T}_F^2}{n(n+2)},
  \qquad\text{with equality exactly when } T\in\Cn .
\end{equation}
With $\delta(T)$ the uniform relative deviation of $\norm{T(x,x)}^2$ from this bound on the unit sphere \textup{(}Definition~\ref{def:defect}\textup{)}, the minimum over $T$ below is attained in each dimension, and
\begin{equation}\label{eq:A:gap}
  \inf_{\substack{n\ge3\\ n\notin\{5,8,14,26\}}}\ \min_{T\ne0}\ \delta(T)=\frac1{14},
\end{equation}
attained only by $s^3-3s\abs{y}^2$ on $\R^3$, up to scale and orthogonal change of variables. Cartan's cubics are rigid, in that there is an absolute constant $c>0$ with
\begin{equation}\label{eq:A}
  \delta(T)\;\ge\;c\,\frac{\dist_F(T,\Cn)}{\norm{T}_F}.
\end{equation}
\end{introtheorem}
Outside the four Cartan dimensions $5,8,14,26$, the cone is $\{0\}$, so \eqref{eq:A} reduces to $\delta(T)\ge c$. In those four dimensions it bounds the distance to the cone in terms of the deviation.
By Remark~\ref{rem:constant}, the largest constant $c_{\mathrm{opt}}$ valid in \eqref{eq:A} for all $n\ge3$ lies in $[1/100,1/14]$.
For a bound using only the excess of the peak, see Corollary~\ref{cor:onesided}.

Averaging and the classification of harmonic solutions of the cubic
eikonal equation $\|\nabla f\|^2=9\|x\|^4$ by Cartan and Tkachev give \eqref{eq:A:floor} and its equality case
(Proposition~\ref{prop:floor}). In three fields the equality case
of \eqref{eq:A:gap} follows from the ranks of the three slices $T(e_i,\cdot)$
(Proposition~\ref{prop:ternary}).

For $n\ge4$ normalize $\|T\|_F^2=n(n+2)/2$ and assume $\delta=\delta(T)\le1/14$.
At a unit maximizer $e$ of $f_T$, the symmetric operator $x\mapsto T(e,x)$
splits $e^\perp$ into spectral subspaces $U,V$ with eigenvalues near $1/2$ and $-1$, respectively.
For $v\in V$ the form $2T(\cdot,\cdot,v)/\sqrt3$ on $U$ gives a symmetric matrix $P(v)$.
This pencil depends linearly on $v$, and for unit $v$ its square lies within $5\delta$
of the identity in operator norm (Lemmas~\ref{lem:split} and~\ref{lem:pencil}).

For fixed unit $v_0\in V$, the positive and negative spectral spaces of $P(v_0)$ have the same dimension $m$.
For $z\in V$ perpendicular to $v_0$ and $x$ in the positive space,
project $P(z)x$ onto the negative space.
For fixed unit $x$ this map in $z$ is bijective (Lemma~\ref{lem:product}), so $\dim V=m+1$ and $n=1+2m+(m+1)=3m+2$.
In orthonormal coordinates this gives a bilinear product on $\R^m$ whose relative error in multiplying squared lengths is at most $5\delta/(1-5\delta)<1$, so it has no zero divisors.
The theorem of Bott and Milnor, which also follows from Adams's theorem on
vector fields on spheres, now gives $m\in\{1,2,4,8\}$.
Appendix~\ref{app:formalization} gives an elementary alternative that uses sharper bounds on $P$ before the projection.

For $\delta\le1/100$, replacing the matrices by ones satisfying
$P(v)^2=\|v\|^2 I$ gives a nearby Cartan cubic and the rigidity
estimate \eqref{eq:A}
(Lemma~\ref{lem:normalform} and Theorem~\ref{thm:stab}).
The resulting product is multiplication in $\R$, $\C$, $\HH$ or $\OO$
up to independent orthogonal changes of coordinates on the three spaces
(Remark~\ref{rem:veronese}). The octonions and the group $F_4$ at $n=26$
enter only through this equality case and are not assumed anywhere.

\Needspace{3\baselineskip}
Wess and Zumino introduced the original four-dimensional model
\cite{WessZumino1974}. Theorem~\ref{thm:B} concerns the one-loop flow of the real-superfield
model of Liendo~and~Rong \cite[(1.1)--(1.2)]{LiendoRong2021} near four
dimensions.
Its cubic coupling $\kappa$ is a symmetric trilinear form that flows down the gradient of a potential $A$ with lower bound $A_*$.
For $\kappa\ne0$ its shape $\hat\kappa$ is the rescaling to strength $n(n+2)/2$.
The quartic excess $X(\kappa)$ measures how far the quartic part $A_4(\hat\kappa)$ lies above its own lower bound, with a factor of $4/3$ (Section~\ref{sec:setup:flow}).
Write $\On$ for the orthogonal orbit of the Cartan cubic at this strength, empty in the other dimensions.

\leannote{route}{\leandecl{Challenge.CartanRigidity.theorem_B}, compared. Both parts use the matrix argument in the dimension step of Lemma~\ref{lem:product}.}
\begin{introtheorem}\label{thm:B}
Let $n\ge3$. The one-loop potential \eqref{eq:setup:A} satisfies
$A(\kappa)\ge A_*$, with equality exactly on $\sqrt{2/(n+10)}\,\On$.
For $\kappa\ne0$, let $\hat\kappa$ and $X(\kappa)$ be the shape and
quartic excess in \eqref{eq:setup:X}. For every $\kappa_0\ne0$ the equation
$\dot\kappa=-\nabla A(\kappa)$ has a unique solution with $\kappa(0)=\kappa_0$ on the forward half-line $s\ge0$. It stays nonzero, and along it $X$ is nonnegative and nonincreasing.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $n\notin\{5,8,14,26\}$, then $X(\kappa)>1/196$ for every $\kappa\ne0$, and $A(\kappa)-A_*>1/[66(n+10)^2]$ for every $\kappa$.
\item If $X(\kappa_0)\le1/196$ for some $\kappa_0\ne0$, then $n\in\{5,8,14,26\}$, the solution from $\kappa_0$ converges to a single point of $\sqrt{2/(n+10)}\,\On$, and its shape $\hat\kappa(s)$, with $\hat\kappa_0=\hat\kappa(0)$, satisfies
\[
  \dist_F(\hat\kappa_0,\On)\le\tfrac12\sqrt{X(\kappa_0)},\qquad \operatorname{length}(\hat\kappa)\le\tfrac23\sqrt{X(\kappa_0)} .
\]
\end{enumerate}
\end{introtheorem}
For $\kappa_0\ne0$, the bound $A(\kappa_0)-A_*\le1/[66(n+10)^2]$ implies the hypothesis of part~(ii), by the minimization at fixed shape in Proposition~\ref{prop:gap}.
The threshold $1/196$ is the square of $1/14$, the least value of $\delta$ outside the Cartan dimensions, in \eqref{eq:A:gap}.
By Lemma~\ref{lem:squares}, $\delta^2\le X$, with strict inequality when $X>0$. The condition $\delta\le1/14$ alone does not imply $X\le1/196$.
The cubic $s^3-3s\abs{y}^2$ in three variables attains $1/14$ and has constant energy, but $X=85/98$
(Example~\ref{ex:reducible:flow}). Among nonzero couplings with constant
energy on the sphere, only multiples of Cartan's cubics retain this
property to first order along the flow (Proposition~\ref{prop:round-flow}).

For Theorem~\ref{thm:B}, the difference $A-A_*$ is written as a multiple of a sum of squares, which gives the lower bound and its equality case. The restriction on $n$ comes from \eqref{eq:A:gap}. In part (ii) the Hessian of $A$ bounds the gradient of $X$ near $\On$ on the sphere $\norm{\kappa}_F^2=n(n+2)/2$ from below, so that along the flow $X$ tends to zero and $\hat\kappa$ moves a finite length.

For $26$ fields the compact group $F_4$ acts on the traceless part
of the Jordan algebra of Hermitian $3\times3$ octonionic matrices.
Baez identifies $F_4$ as the automorphism group of the full algebra \cite[\S\S3.4, 4.2]{Baez2002},
\cite[Week~163, pp.~88--89]{BaezFindsIV}. The orthogonal symmetry group of the $26$-variable
Cartan cubic is $F_4$ \cite[companion, Proposition~A.3(d)]{OwnCartanPlanes2026}. In suitable orthonormal coordinates the
Cartan cubic restricts to $\operatorname{Re}z^3$ on each of thirteen
mutually orthogonal planes \cite[main paper, Proposition~6.3, (6.4)]{OwnCartanPlanes2026}.
For a nonzero interaction attaining \eqref{eq:A:floor}, five mutually orthogonal planes closed under $x\mapsto T(x,x)$ force $n=26$
(Corollary~\ref{cor:fiveplanes}).

\subsection{Relation to earlier work}\label{sec:intro:known}
\paragraph{Cartan's cubics.}
Cartan recovered a bilinear product multiplying lengths in the
equality case \cite[Part~I, \S I, no.~4, (14), p.~339]{Cartan1939Isoparametric}.
See also Console, Fino and Thorbergsson \cite[(1.3)--(1.4)]{ConsoleFinoThorbergsson2013}.
Tkachev classified
all cubic solutions of $\norm{\nabla f}^2=9\norm{x}^4$
\cite[Theorem~1.1]{Tkachev2010Eiconal} and related them to cubic Jordan
algebras \cite[Theorem~1]{Tkachev2012JordanEiconal}, with an addendum
\cite{Tkachev2016Addendum}. His harmonic bound uses the Dirichlet
energy and Kellogg's gradient inequality
\cite[\S6, Theorem~IV]{Kellogg1928}
\cite[Remark~3.6, Theorem~4.1]{Tkachev2026}, citing also Szeg\H{o}
\cite{Szego1928}, and he shows that the bound is not attained outside the
dimensions of harmonic cubic solutions of the eikonal equation \cite[Remark~4.2]{Tkachev2026}.

\paragraph{Algebras of cubic forms.}
The product $xy=T(x,y)$ gives a commutative algebra with
$\ip{xy}z=\ip{x}{yz}$ \cite{NadirashviliTkachevVladut2014}.
Fox and Tkachev characterize when
$E_\theta(x)=\norm{x^2}^2-\theta\norm{x}^4$ is conserved along
$\dot x=x^2$ and when it vanishes identically
\cite[(5.5), Theorem~5.1(i),(iii)]{FoxTkachevIdempotent2026}.
Thus $\delta(T)=\max_{\norm{x}=1}|E_{r_T}(x)|/r_T$ for $T\ne0$.
For related algebraic identities see Fox and Tkachev
\cite[Corollary~4.6, Definition~4.14]{FoxTkachev2026Cones}, Tkachev
\cite[\S10.2]{Tkachev2021OneHalf} and Cui
\cite[Lemma~9.14, Theorem~7.2]{Cui2026}.

\paragraph{Tensor norms.}
The spectral norm $\|T\|_\sigma$ is the maximum of $|T(x,y,z)|$ over
three unit vectors. By Banach's theorem
\cite[\S3, Hilfssatz~2]{Banach1938} it equals $\max |f_T(x)|$
on the unit sphere, and hence also $\max\|T(x,x)\|$, which lies between the two. The minimum of
$\|T\|_\sigma/\|T\|_F$ over nonzero forms is the best rank-one
approximation ratio of the space \cite[(2.4)--(2.5)]{Qi2011}.
For arbitrary cubic tensors the ratio is at least $1/n$, by a sum over
the slices obtained by fixing one index, given by Li, Nakatsukasa, Soma and Uschmajew
\cite[\S2.1, (1.10)]{LiNakatsukasaSomaUschmajew2018} and recorded by Kozhasov and
Tonelli-Cueto \cite[(1.7), Remark~3.10]{KozhasovTonelliCueto2022}.
That $1/n$ is the right order for $n\times n\times n$ tensors goes back to
Cobos, K\"uhn and Peetre \cite{CobosKuhnPeetre1992,CobosKuhnPeetre1999}, as
cited by Tkachev \cite[\S6.4]{Tkachev2026} and by Li, Nakatsukasa, Soma and
Uschmajew \cite[(2.12)]{LiNakatsukasaSomaUschmajew2018}.
By \eqref{eq:A:floor} the ratio for symmetric cubics is at least
$\sqrt{2/[n(n+2)]}$, with equality, among $n\ge3$, only in the four Cartan dimensions.
Agrachev, Kozhasov and Uschmajew obtain $1/2$ and $1/\sqrt7$ for binary
and ternary cubics respectively
\cite[Theorems~1.1--1.2]{AgrachevKozhasovUschmajew2020}.

\paragraph{Composition of quadratic forms.}
A length-multiplying bilinear product satisfies $\|xy\|=\|x\|\|y\|$.
If the inputs and output have a common positive dimension, ordinary multiplication gives the case $1$, and Hurwitz proved that the only other possibilities are $2,4,8$
\cite[pp.~309, 312--314]{Hurwitz1898}. For two equal dimensions and a third allowed to vary, see Radon
\cite{Radon1922} as cited by Eckmann \cite[pp.~359, 365]{Eckmann1943} and Shapiro
\cite{Shapiro2000}. The restriction for bilinear products without zero
divisors is due to Bott and Milnor \cite[Corollary~1]{BottMilnor1958}
and also follows from Adams's theorem
\cite[Theorem~1.1]{Adams1962}. Section~\ref{sec:hurwitz}
gives quantitative estimates for approximate length multiplication.

\paragraph{Multi-field fixed points.}
Pang, Rong and Su study the four invariant cubics in the scalar theory
in $6-2\epsilon$ dimensions \cite[(2.9)--(2.10), Table~3]{PangRongSu2016}.
Rong and Su treat the corresponding superpotentials in $4-\varepsilon$
dimensions \cite[\S\S2.2--2.3, (2.10)--(2.12)]{RongSu2019}.
Osborn and Stergiou
\cite[(C.5)--(C.7)]{OsbornStergiou2018} and Jack, Osborn and Steudtner
\cite[(8.42)--(8.48)]{JackOsbornSteudtner2023} treat the cubic family
under additional contraction identities. For quartic fixed points,
Rychkov and Stergiou bound the coupling norm from above
\cite[(5.21)]{RychkovStergiou2019}, Hogervorst and Toldo bound it from
below at nonzero fixed points \cite[(3.9)--(3.10)]{HogervorstToldo2021}
and Osborn and Stergiou study when the bound is attained
\cite[(1.1)--(1.2)]{OsbornStergiou2021}. Pannell and Stergiou give a
bound for scalar--fermion theories \cite[(2.60)]{PannellStergiou2023}.

\paragraph{The author's earlier AI-generated work.} The gradient structure of the flow,
the bound $A\ge A_*$ with its equality case, the Hessian of $A$ normal to the
Cartan orbit, local convergence and the thirteen-plane form of the
$26$-field cubic are in an earlier AI-generated result of the author
\cite[\S6.2, Prop.~6.3; companion, Lemma~8.2, Props.~8.5(a), A.5]{OwnCartanPlanes2026}.
Theorem~\ref{thm:B}(ii) gives the sufficient condition $X(\kappa_0)\le1/196$ for convergence at any positive initial strength.
Another earlier AI-generated result of the author, that $\HH^3$ has at
most four mutually unbiased bases
(orthonormal bases with squared inner-product modulus $1/3$ between vectors from different bases) \cite[Thm.~7]{OwnMUB2026}, is used in
Corollary~\ref{cor:fiveplanes}.

 \section{Cubic interactions}\label{sec:setup}

\subsection{Notation and the deviation}\label{sec:setup:notation}
Let $T$ be a symmetric trilinear form on $\R^n$, with $n\ge2$ for the notation below.
A cubic is given by $T$ or its diagonal $f_T(x)=T(x,x,x)$.
In field theory it is an interaction, and in the flow a coupling $\kappa$.
With $\ip{T(x,y)}{z}=T(x,y,z)$, the vector square $T(x,x)$ is $x^2$ in the commutative algebra with product $xy=T(x,y)$.
In an orthonormal basis the trace vector $h(T)=\sum_i T(e_i,e_i)$ gives $\Delta f_T(x)=6\ip{h(T)}x$, while $\nabla f_T(x)=3T(x,x)$.

Write $L^*$ for the Euclidean adjoint and $\|L\|_{\op}$ for the operator norm of a linear map $L$.
Expectation $\E$ uses uniform probability on the unit sphere, and $\operatorname{sym}$ averages over permutations of the free indices.
Here $M$ is the Gram matrix of the slices $(T_{iab})_{ab}$, $F$ and
$R$ are the coefficient tensors of $8V_T(x)$ and $\|x\|^4$, and $\mathcal P$ puts four copies of $T$ at the
vertices of a tetrahedron and sums over one index per edge.
\begin{align}
  \norm{T}_F^2&=\sum_{i,j,k}T_{ijk}^2, & h_i&=\sum_a T_{iaa}, & M_{ij}&=\sum_{a,b}T_{iab}T_{jab},\label{eq:setup:hM}\\
  F_{ijkl}&=\operatorname{sym}\sum_a T_{ija}T_{kla}, & R_{ijkl}&=\operatorname{sym}\,\delta_{ij}\delta_{kl}, & \mathcal P&=\sum T_{ijk}T_{iab}T_{jac}T_{kbc}.\label{eq:setup:FRP}
\end{align}

\begin{definition}\label{def:defect}
For $T\in\Sym^3(\R^n)$ put
\[
 N=\frac{n(n+2)}2,\qquad
 r_T=\frac{\|T\|_F^2}{N},\qquad V_T(x)=\tfrac18\|T(x,x)\|^2 .
\]
For $T\ne0$, the uniform relative deviation of $8V_T$ from $r_T$ on the unit sphere is
\[
 \delta(T)=\max_{\|x\|=1}\left|\frac{8V_T(x)}{r_T}-1\right|.
\]
\end{definition}
By Lemma~\ref{lem:mean}, $8\E V_T\ge r_T$, with equality exactly when $h(T)=0$.
When $T\ne0$ and $\delta(T)=0$, $8V_T$ equals the averaging bound $r_T$ everywhere on the sphere. Thus $f_T$ is harmonic, and by homogeneity $f_T/\sqrt{r_T}$ satisfies the eikonal equation in Theorem~\ref{thm:setup:cartan}.

\subsection{Cartan's cubics and the eikonal equation}\label{sec:setup:cartan}
\begin{definition}\label{def:cone}
For $\mathbb D=\R,\C,\HH,\OO$, the traceless Hermitian
$3\times3$ matrices over $\mathbb D$ have dimension $n=2+3\dim_\R\mathbb D$.
Use the trace metric $\ip{X}{Y}=\tr(X\circ Y)$, where
$X\circ Y=(XY+YX)/2$ is the Jordan product. The normalized Cartan cubic is
\[
 f(\Theta)=3\sqrt6\det\Theta=\sqrt6\,\tr(\Theta^{\circ3}),
\]
where $\det$ is the Jordan determinant, which equals $\tfrac13\tr(\Theta^{\circ3})$ on these traceless matrices, and $\Theta^{\circ3}$ is the cube in the Jordan product.
Tkachev uses the metric with squared norm $\tr(X^{\circ2})/3$ and the
polynomial $\sqrt2\det X$ \cite[Theorem~1($\alpha$)]{Tkachev2012JordanEiconal}.
The isometry $X=\sqrt3\,\Theta$ gives the displayed normalization.
The Cartan orbit $\On$ is the $O(n)$-orbit of the symmetric trilinear form with diagonal $f$,
and the Cartan cone $\Cn=\{aC:a\in\R,\ C\in\On\}$ is the set of its real multiples in tensor space.
A Cartan cubic is a nonzero element of $\Cn$, and a normalized one an element of $\On$.
In all other dimensions set $\On=\varnothing$ and $\Cn=\{0\}$.
\end{definition}

Cartan classified the harmonic cubic solutions of the eikonal equation
\cite[Part~I, \S I, nos.~1--6, (1), (2), (13)--(17), pp.~336--341]{Cartan1939Isoparametric}.
Tkachev extended the classification to all cubic solutions
\cite[Theorem~1.1]{Tkachev2010Eiconal}, adding the second alternative below.
\leannote{different}{For $T$ with $h(T)=0$, $\|T(x,x)\|^2=\|x\|^4$: \leandecl{eikonal_traceFree_classification}, from cartan-cubic-planes. Separately, for $h(T)\ne0$: \leandecl{ThirteenPlanes.ClosedBlocks.tkachevNonharmonic} there. The passage from $f$ to $T$ has no declaration.}
\begin{quoted}[Cartan; Tkachev]\label{thm:setup:cartan}
Let $n\ge3$ and let $f$ be a harmonic cubic form on $\R^n$ with
$\|\nabla f\|^2=9\|x\|^4$. Then $n\in\{5,8,14,26\}$ and the symmetric
trilinear form with diagonal $f$ lies in $\On$. Without the harmonicity
assumption, $f$ is either as above or, after an orthogonal change of
variables, $f=x_1^3-3x_1\sum_{j>1}x_j^2$.
\end{quoted}

\subsection{The theorems of Adams and Hurwitz}\label{sec:setup:hurwitz}
For $d=u2^{4j+i}$ with $u$ positive odd, $j\ge0$ and $0\le i\le3$, put
$\rho(d)=8j+2^i$. Adams bounds the number of independent tangent fields \cite[Theorem~1.1]{Adams1962}.
\leannote{hand}{No formal proof uses it; the dimension step of Lemma~\ref{lem:product} replaces it.}
\begin{quoted}[Adams]\label{thm:setup:adams}
The sphere $S^{d-1}$ admits at most $\rho(d)-1$ everywhere linearly
independent continuous tangent vector fields.
\end{quoted}
For the unital case of Hurwitz's composition theorem see Baez
\cite[Theorem~1]{Baez2002} and Hurwitz's sum-of-squares calculation
\cite[pp.~309, 312--314]{Hurwitz1898}.
\leannote{formal}{\leandecl{hurwitz_unital}, by an isomorphism that is an isometry, from the classification of composition algebras in a dependency.}
\begin{quoted}[Hurwitz]\label{thm:setup:hurwitz}
For $d\ge1$, a bilinear map $\mu\colon\R^d\times\R^d\to\R^d$ with a unit element and
$\|\mu(x,y)\|=\|x\|\|y\|$ for all $x,y$ is isomorphic to the product of
$\R$, $\C$, $\HH$ or $\OO$.
\end{quoted}

\subsection{The one-loop potential}\label{sec:setup:flow}

The flow of Theorem~\ref{thm:B} is $\dot\kappa=-\nabla A(\kappa)$ in time $s$, with $A$ a polynomial of degree four in the entries of $\kappa$.
In terms of the slices $Y_i=(Y_{iab})_{ab}$ of a cubic $Y$, the quantities $M$ and $\mathcal P$ of
\eqref{eq:setup:hM} and \eqref{eq:setup:FRP} are $M_{ij}=\tr(Y_iY_j)$ and $\mathcal P=\sum_{i,j}\tr(Y_iY_jY_iY_j)$. In the second trace the four matrix indices run round a cycle and the repeated slice indices $i,j$ join opposite vertices.
\begin{equation}\label{eq:setup:A}
 \begin{aligned}
 A(\kappa)&=-\tfrac14\norm{\kappa}_F^2+A_4(\kappa),&
 A_4(\kappa)&=\tfrac38\tr M(\kappa)^2+\tfrac12\mathcal P(\kappa),\\
 k^2&=\frac{2}{n+10},\quad k>0,&
 A_*&=-\frac{Nk^2}{8}=-\frac{n(n+2)}{8(n+10)} .
 \end{aligned}
\end{equation}
Liendo and Rong describe the formal $4-\varepsilon$ Gross--Neveu--Yukawa continuation of the
three-dimensional $\mathcal N=1$ Wess--Zumino model with $n$ real superfields
\cite[(1.1)--(1.2)]{LiendoRong2021}. Write the renormalized cubic coupling as
$g=4\pi\sqrt\varepsilon\,\kappa$ and set the infrared time to
$s=\varepsilon\log(\mu_0/\mu)$, with $\varepsilon,\mu_0,\mu>0$. This time grows as the scale $\mu$ decreases.
The cubic superpotential $W(\phi)=g(\phi,\phi,\phi)/6$ has scalar potential
$\|\nabla W(\phi)\|^2/2=V_g(\phi)$, the energy of Section~\ref{sec:intro}. With the relevant deformations tuned
away, the one-loop equation of Liendo and Rong
\cite[(2.1)--(2.3)]{LiendoRong2021} becomes $\dot\kappa=-\nabla A(\kappa)$
in the Frobenius metric, with the normalization of the author's earlier
companion \cite[Lemma~8.2]{OwnCartanPlanes2026}.
All flow assertions concern this one-loop equation alone, and
Theorem~\ref{thm:A} does not depend on the model.
In components, with repeated indices summed,
\[
 \dot\kappa_{ijk}=\tfrac12\kappa_{ijk}-\tfrac12(\kappa_{ija}M_{ak}+\kappa_{ika}M_{aj}+\kappa_{jka}M_{ai})-2\kappa_{iab}\kappa_{jac}\kappa_{kbc}.
\]
The one-loop anomalous dimension matrix is $M(g)/(32\pi^2)$
\cite[(2.2)]{LiendoRong2021}, so fixing $\norm{g}_F^2$ fixes its trace.
For chiral superfields with a homogeneous superpotential of arbitrary
degree, Jack and Jones give a gradient formula for the leading flow
\cite[(2.1), (2.15), (3.2), (3.5)--(3.8)]{JackJones2026}.
For the cubic family in scalar theories see Osborn and Stergiou
\cite[Appendix~C, (C.5)--(C.7)]{OsbornStergiou2018}.
Jack, Osborn and Steudtner take a single coupling multiplying a traceless
symmetric tensor $d$ with $M(d)=\alpha_d I$ and further contraction
identities \cite[(8.29)--(8.30), (8.40)]{JackOsbornSteudtner2023}.
At their lower bound for the contraction coefficient $\beta_d$,
$F(d)=K R$ with $K=2\alpha_d/(n+2)$, where $n$ is their $n_s$.
In their matrix normalization $K=1/6$ for $n=5,8,14,26$, so
$T=\sqrt6\,d$ satisfies $F(T)=R$
\cite[(8.18)--(8.19), (8.42)--(8.48)]{JackOsbornSteudtner2023}.

For $\kappa\ne0$ its shape $\hat\kappa$ and quartic excess $X(\kappa)$ are given by
\begin{equation}\label{eq:setup:X}
  X(\kappa)=\tfrac43\Bigl(A_4(\hat\kappa)-\tfrac{n(n+2)(n+10)}{32}\Bigr),\qquad \hat\kappa=\sqrt{N}\,\frac{\kappa}{\norm{\kappa}_F}.
\end{equation}
By Lemma~\ref{lem:squares} the excess is nonnegative and, for $n\ge3$, vanishes exactly when $\hat\kappa\in\On$. In the four Cartan dimensions the subtracted constant is $A_4$ on $\On$. The factor $4/3$ gives $\|F(\hat\kappa)-R\|_F^2$ coefficient one.
 \section{The averaging bound}\label{sec:floor}

\subsection{Equality exactly at Cartan's cubics}\label{sec:floor:bound}
\leannote{formal}{\leandecl{sphereAverage_norm_squareMap_sq_eq_trVector}, \leandecl{norm_sq_div_le_sphereAverage_norm_squareMap_sq}.}
\begin{lemma}\label{lem:mean}
For $T\in\Sym^3(\R^n)$,
\begin{equation}\label{eq:mean}
 8\E V_T(x)=\frac{2\|T\|_F^2+\|h(T)\|^2}{n(n+2)}\ge r_T.
\end{equation}
\end{lemma}
\begin{proof}
For a uniform unit vector,
$\E[x_i x_j x_k x_l]=(\delta_{ij}\delta_{kl}
+\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})/[n(n+2)]$.
Contracting against $\sum_a T_{ija}T_{kla}$ gives
$\|h(T)\|^2$ from the first pairing and $\|T\|_F^2$ from each of the other two.
\end{proof}

\leannote{route}{Direct proofs for the four matrix spaces, e.g.\ \leandecl{realCartanCubic_squareMap_matrix}. See \leandecl{norm_squareMap_of_mem_orbit}, \leandecl{trVector_eq_zero_of_mem_orbit}, \leandecl{norm_sq_of_mem_orbit}.}
\begin{lemma}\label{lem:cartan-sphere}
For the normalized Cartan cubic of Definition~\ref{def:cone} the vector square is
$\sqrt6\,(\Theta^{\circ2}-\|\Theta\|^2 I/3)$, of norm $\|\Theta\|^2$, and the trace vector
vanishes. Consequently $\|C\|_F^2=N$ for $C\in\On$.
\end{lemma}
\begin{proof}
The vector square, its norm and harmonicity in this normalization are given
in earlier work of the author \cite[main paper, Example~2.5, pp.~6--7]{OwnCartanPlanes2026}.
Since $\Delta f_C(x)=6\ip{h(C)}x$, the trace vector vanishes, and
\eqref{eq:mean} gives $\|C\|_F^2=N$.
\end{proof}

\leannote{route}{\leandecl{reference_le_peak}, \leandecl{iSup_energy_eq_iff}: the quartic $r_T\|x\|^4-8V_T$, nonnegative with mean zero, vanishes by Theorem~\ref{lem:radau}, instead of by continuity.}
\begin{proposition}\label{prop:floor}
For every nonzero $T\in\Sym^3(\R^n)$, $n\ge3$,
\[
 \max_{\|x\|=1}V_T(x)\ \ge\ \frac{\|T\|_F^2}{4n(n+2)},
 \qquad\text{with equality exactly when }T\in\Cn .
\]
\end{proposition}
\begin{proof}
The inequality follows from \eqref{eq:mean}. At equality the maximum
of $8V_T$ on the unit sphere is $r_T$, so its mean is at most $r_T$, and
\eqref{eq:mean} gives $h(T)=0$ and mean exactly $r_T$. The continuous
function $r_T-8V_T\ge0$ then has mean zero and vanishes on the sphere.
Consequently $f_T/\sqrt{r_T}$ is harmonic and satisfies
$\|\nabla(f_T/\sqrt{r_T})(x)\|^2=9\|x\|^4$.
Theorem~\ref{thm:setup:cartan} puts $T/\sqrt{r_T}$ in $\On$. Conversely,
Lemma~\ref{lem:cartan-sphere} gives equality on $\Cn$.
\end{proof}

\begin{remark}\label{rem:banach}
Banach's theorem \cite[\S3, Hilfssatz 2]{Banach1938} gives
\[
 \max_{\|x\|=1}8V_T(x)=\max_{\|x\|=1}|f_T(x)|^2 .
\]
Thus the averaging bound also concerns the spectral and Frobenius norms of
symmetric tensors, as in Agrachev, Kozhasov and Uschmajew \cite[(2.8)--(2.9)]{AgrachevKozhasovUschmajew2020}. On
harmonic cubics it agrees with the degree-three bound of Tkachev
\cite[Theorem~4.1 and (6.7)]{Tkachev2026}, since then
$\E f_T^2=6\|T\|_F^2/[n(n+2)(n+4)]$ on the sphere.
\end{remark}

\subsection{The Chebyshev form is extremal in three fields}\label{sec:ternary}
\begin{remark}\label{rem:axis}
If $T\ne0$ and $8V_T$ is constant on the unit sphere, then by \eqref{eq:mean}
\begin{equation}\label{eq:axis}
 \delta(T)=\frac{\|h(T)\|^2}{2\|T\|_F^2}.
\end{equation}
\end{remark}
\begin{example}\label{ex:reducible}
The Chebyshev form $f_n=s^3-3s\|y\|^2$ on $\R^n=\R\oplus\R^{n-1}$ has vector square
$(s^2-\|y\|^2,-2sy)$, so $8V_T(x)=\|x\|^4$ for every $n$. Its squared Frobenius
norm is $3n-2$ and $h(T)=-(n-2)e_s$. By \eqref{eq:axis},
\[
 \delta(f_n)=\frac{(n-2)^2}{2(3n-2)}:\qquad
 0\ (n=2),\quad \tfrac1{14}\ (n=3),\quad \tfrac15\ (n=4),\quad \tfrac9{26}\ (n=5).
\]
At $n=3$ its energy satisfies $8V_T/r_T=15/14$ on the unit sphere.
\end{example}
On the sphere $f_n$ equals the Chebyshev polynomial $4s^3-3s$. Its squared
spectral-to-Frobenius norm ratio is $1/(3n-2)$, a local minimum in every
dimension $n\ge2$ \cite[Theorem~1.3 and Corollary~1.15]{AgrachevKozhasovUschmajew2020}.
Agrachev, Kozhasov and Uschmajew conjectured global minimality in their
first arXiv version \cite[arXiv v1, Conjecture~1]{AgrachevKozhasovUschmajew2020}.
Their revision uses examples of Li and Zhao to disprove this in large dimensions
\cite[arXiv v2, (1.6), citing their Ref.~16, Theorem~5.3]{AgrachevKozhasovUschmajew2020}. Tkachev obtains
counterexamples for every $n\ge5$ by extending or taking orthogonal sums of
Cartan and binary Chebyshev cubics \cite[Remark~6.6]{Tkachev2026}.
These examples leave the case $n=4$ undecided.

Agrachev, Kozhasov and Uschmajew prove the sharp ternary norm ratio and
its attainment by the Chebyshev form
\cite[Theorem~1.2 and Corollary~1.6]{AgrachevKozhasovUschmajew2020}, as Tkachev records
\cite[Remark~5.4]{Tkachev2026}.
For uniqueness, the proof below uses the ranks of the tensor slices.
Compare their proof of Theorem~1.5 \cite[\S3.2]{AgrachevKozhasovUschmajew2020}.
\leannote{route}{\leandecl{one_div_fourteen_le_deviation}, \leandecl{isTernary_of_deviation_eq}, converse \leandecl{deviation_eq_of_isTernary}; the lower bound is proved by the slice ranks in Lean.}
\begin{proposition}\label{prop:ternary}
For every nonzero $T\in\Sym^3(\R^3)$, $\delta(T)\ge1/14$, with equality
only for $s^3-3s\|y\|^2$ up to scale and orthogonal change of variables.
\end{proposition}
\begin{proof}
Normalize $\max_{\|x\|=1}\|T(x,x)\|=1$. By Remark~\ref{rem:banach} this gives $\|T\|_\sigma=1$.
The ternary norm bound $\|T\|_\sigma/\|T\|_F\ge1/\sqrt7$ of Agrachev, Kozhasov and Uschmajew \cite[Theorem~1.2]{AgrachevKozhasovUschmajew2020}
gives $\|T\|_F^2\le7$. Hence $\delta(T)\ge 15/(2\|T\|_F^2)-1\ge1/14$.

At equality $\|T\|_F^2=7$. The symmetric slice $B_x=T(x,\cdot)$ is a
contraction for unit $x$, since $|\ip{B_xy}y|=|\ip{x}{T(y,y)}|\le1$ for unit $y$. The odd function
$\det B_x$ vanishes at a unit vector $e_1$ and again at a unit vector
$e_2$ on the perpendicular great circle. Complete to an orthonormal
basis. The squared Frobenius norms of the three slices sum to $7$ and
are bounded by $2$, $2$ and $3$, respectively (a symmetric contraction of $\R^3$ has three eigenvalues of absolute value at most $1$, and one of them is zero when the determinant vanishes), so $B_{e_3}$ is orthogonal.
Put $v=T(e_3,e_3)$. For any unit $x\perp e_3$, both $e_3\pm x$ have norm $\sqrt2$, so
$\|v+T(x,x)\pm2B_{e_3}x\|^2\le4$.
Averaging cancels the cross terms and gives $\|v+T(x,x)\|^2+4\|B_{e_3}x\|^2\le4$.
Since $\|B_{e_3}x\|=1$, $T(x,x)=-v$ on the perpendicular unit circle. By homogeneity
and polarization, $T(x,y)=-\ip{x}{y}v$ on the plane. Given a unit
$y$ in the plane, take a unit $x$ in the plane perpendicular to $y$.
Then $\ip{v}{y}=-T(x,x,y)=-\ip{T(x,y)}x=0$, so $v=\pm e_3$, since $\|v\|=\|B_{e_3}e_3\|=1$.
Expanding $f_T$ gives $\pm(s^3-3s\|y\|^2)$. Example~\ref{ex:reducible}
gives equality for this form.
\end{proof}

\subsection{Bounding the deviation by the peak alone}\label{sec:floor:peak}
For a nonnegative homogeneous form of degree $2k$ on $\R^n$,
Blekherman's bound on the spherical maximum is $\binom{n+k-1}{k}$
times the spherical mean, with a sharp constant
\cite[Theorem~6.3]{Blekherman2004}. His equivalent bounds on the mean
in terms of the extrema \cite[Corollary~6.6]{Blekherman2004} give the first
inequality in Corollary~\ref{cor:onesided} directly. The dual form of the maximum bound is the lower bound of
Delsarte, Goethals and Seidel on the size of spherical designs
\cite[Theorems~5.10--5.12]{DelsarteGoethalsSeidel1977}, and for squares
of quadratic forms it is a case of a bound of Barvinok
\cite[Corollary~3.1]{Barvinok2002}. Dai, Gorbachev and Tikhonov use
Gauss--Radau quadrature in the same way on the sphere
\cite[Proposition~5.2]{DaiGorbachevTikhonov2020}, and Graham uses the
quadrature of Levenshtein for the two-point linear programming bound on
spherical designs \cite{Graham2026}.
\leannote{formal}{\leandecl{apply_le_mul_sphereAverage_of_nonneg}, with proof.}
\begin{quoted}[Blekherman]\label{lem:radau}
Let $P\ge0$ be a homogeneous quartic on $\R^n$ and $D=n(n+1)/2$. Then
$\max_{\Sn}P\le D\,\E_{\Sn}P$.
\end{quoted}

\leannote{route}{\leandecl{deviation_le_mul_excess} via Theorem~\ref{lem:radau}; \leandecl{onesided_stab}, with \leandecl{stab_theorem} for attainment and the dimension step of Lemma~\ref{lem:product} in place of Adams's theorem.}
\begin{corollary}\label{cor:onesided}
Let $n\ge2$ and $T\ne0$. Put $\eta=\max_{\|x\|=1}8V_T(x)/r_T-1$, the relative excess of the peak,
and $D=n(n+1)/2$. Then
$\delta(T)\le(D-1)\eta$. If moreover $n\ge3$ and $(D-1)\eta\le1/100$, the
conclusion of Theorem~\ref{thm:stab} holds with $(D-1)\eta$ in place of
$\delta(T)$.
\end{corollary}
\begin{proof}
The nonnegative quartic $P(x)=(1+\eta)\|x\|^4-8V_T(x)/r_T$ has spherical
mean $1+\eta-8\E V_T/r_T\le\eta$ by \eqref{eq:mean}.
By Theorem~\ref{lem:radau},
$\max P\le D\eta$. Subtracting $\eta$ bounds the low side of $8V_T/r_T-1$
by $(D-1)\eta$. The high side is $\eta$, which is at most $(D-1)\eta$
since $D\ge3$ for $n\ge2$.
When $n\ge3$ and $(D-1)\eta\le1/100$, Theorem~\ref{thm:stab} gives a Cartan cubic of the same strength within relative Frobenius distance $13(D-1)\eta$.
\end{proof}
 \section{A tolerant Hurwitz theorem}\label{sec:hurwitz}\label{sec:approx}
For a trilinear form on three copies of $\R^d$,
$\|T\|_F\le d\|T\|_\sigma$, by a sum over slices \cite[\S2.1]{LiNakatsukasaSomaUschmajew2018}. The comparison of these two
norms for trilinear forms goes back to Cobos, K\"uhn and Peetre
\cite{CobosKuhnPeetre1992,CobosKuhnPeetre1999}, as cited by Tkachev
\cite[\S6.4]{Tkachev2026}. Li, Nakatsukasa, Soma and Uschmajew
\cite[(4.1), Theorems~3.5, 4.1--4.2]{LiNakatsukasaSomaUschmajew2018}
characterize equality by orthogonal tensors. With spectral norm one,
these are the forms $\ip{\mu(x,y)}z$ for length-multiplying bilinear maps.
For a bilinear product on $\R^d$ with $d\ge1$, a relative error below one in multiplying squared lengths still forces $d\in\{1,2,4,8\}$. If the error is below $1/d$, a nearby product multiplies lengths exactly.

Slofstra \cite[Lemma~6.3]{Slofstra2011} uses Kazhdan's stability theorem
\cite{Kazhdan1982} as stated by Slofstra \cite[Theorem~6.2]{Slofstra2011}.
For $q$ self-adjoint contractions on a finite-dimensional complex Hilbert
space, an error $0<\varepsilon<1/(250q^2)$ in the Clifford relations
in Slofstra's convention suffices for an exact family within
$5q^2\varepsilon/2$ per generator in operator norm. For finite Abelian groups
Gowers and Hatami allow a change of dimension when using the normalized
Hilbert--Schmidt norm \cite[Theorem~6.12]{GowersHatami2017}.
Here we round on the original real space.

\leannote{stronger}{\leandecl{exists_round_pencil}: the last clause holds for every linear map anticommuting with all the $P(v)$.}
\begin{lemma}[Rounding a symmetric pencil]\label{lem:round}
Let $p,q\ge1$ and let $P\colon\R^q\to\Sym^2(\R^p)$ be a linear family of
symmetric matrices. Suppose $\|P(v)^2-I\|_{\op}\le t<1/q$ for unit $v$. Set
\[
 t_j=\frac{t}{1-jt},\qquad r_j=1-\sqrt{1-t_j},\qquad
 b_j=\frac{t_j}{\sqrt{1-t_j}}\qquad(0\le j<q).
\]
For any orthonormal basis $(v_i)$ of $\R^q$ there are symmetric
matrices $Q_i$ with $Q_iQ_l+Q_lQ_i=2\delta_{il}I$. For
$Q(v)=\sum_i\ip{v}{v_i}Q_i$ one has
\begin{align}
 \sum_i\|P(v_i)-Q_i\|_F^2
   &\le p\sum_{j=0}^{q-1}\big(r_j^2+(q-1-j)b_j^2\big),\label{eq:cost}\\
 \max_{\|v\|=1}\|P(v)-Q(v)\|_{\op}
   &\le r_{q-1}+\sum_{j=0}^{q-2}\sqrt{r_j^2+b_j^2}.\label{eq:opcost}
\end{align}
Any fixed orthogonal involution anticommuting with all the $P(v)$
continues to anticommute with the $Q_i$.
\end{lemma}
We call such a pencil $Q$ exact, that is, $Q(v)^2=\|v\|^2I$ for all $v$, and the $Q_i$ its generators. For $q\ge2$ they form a Clifford system.

\begin{proof}
Here $t_j$ bounds the error after $j$ steps, and $r_j$ and $b_j$ bound the two changes made in the next step.
After $j$ steps the first $j$ matrices are symmetric involutions that anticommute with one another and with each remaining matrix. On the orthogonal complement of the first $j$ directions the error is at most $t_j$. Take the next matrix $B$ and replace
it by $J=\operatorname{sign}B$, replacing each eigenvalue by its sign.
The change in each eigenvalue is at most $r_j$.
For the matrix $L$ in any remaining unit direction perpendicular to the
chosen one, testing $(B\pm L)/\sqrt2$ gives
$\|BL+LB\|_{\op}\le2t_j$. Write
\[
 D=\tfrac12(L+JLJ),\qquad H=\tfrac12(L-JLJ).
\]
The sign spaces of $B$ are the sums of its eigenspaces for positive and for
negative eigenvalues, and its sign splitting is the decomposition into them.
In this splitting $D$ is block diagonal and $H$ is off-diagonal, so $H$ exchanges the sign spaces and anticommutes with $J$. On a unit eigenvector $w$ of a diagonal
block with eigenvalue $\lambda$, the vectors $Hw$ and $Bw$ lie in different sign spaces, and on a sign space the eigenvalues of $B$ have one sign and absolute value at least $\sqrt{1-t_j}$, so
$|\ip{(BL+LB)w}w|=2|\lambda|\,|\ip{Bw}w|
\ge2|\lambda|\sqrt{1-t_j}$. Hence $\|D\|_{\op}\le b_j$.
Keep $H$. Since
\[
 H^2+D^2=\tfrac12(L^2+JL^2J),
 \qquad \|H^2-I\|_{\op}\le t_j+b_j^2=\frac{t_j}{1-t_j},
\]
the error is at most $t_{j+1}$ whenever a matrix remains.

Each earlier involution that anticommutes with $B$ also anticommutes
with $J$, by oddness of the sign function. Its anticommutation with $L$
therefore passes to $H$. All later changes to $H$ preserve anticommutation with $J$, so they are off-diagonal in this same splitting and Frobenius orthogonal to the discarded $D$. Adding the squared changes, using
$\|D\|_F^2\le p\|D\|_{\op}^2$, proves \eqref{eq:cost}. For a unit
combination with current coefficient $a$ and remaining coefficient
vector of length $b$, the change is at most $|a|r_j+b\,b_j$ in
operator norm. Since $a^2+b^2\le1$, summation gives \eqref{eq:opcost}.
\end{proof}

The Frobenius norm of a bilinear map $\mu$ is that of the trilinear form $\ip{\mu(x,y)}z$.

\leannote{part}{\leandecl{Challenge.CartanRigidity.tolerant_hurwitz}, compared. It proves both distance bounds and the $\varepsilon\le1/16$ clause. The dimension follows in Lean for $\varepsilon\le31/169$ or $\varepsilon<1/d$. See Appendix~\ref{app:formalization}.}
\begin{theorem}[Tolerant Hurwitz theorem]\label{thm:tolerant}
Let $d\ge1$ and $\varepsilon\ge0$. Suppose $\mu\colon\R^d\times\R^d\to\R^d$ is bilinear and for all $x,y$ satisfies
\[
 \left|\|\mu(x,y)\|^2-\|x\|^2\|y\|^2\right|
        \le\varepsilon\|x\|^2\|y\|^2 .
\]
If $\varepsilon<1$, then $d\in\{1,2,4,8\}$. If $\varepsilon<1/d$,
there is an exact length-multiplying bilinear map $\mu_0$ with
\begin{align*}
 \frac{\|\mu-\mu_0\|_F^2}{d^2}
 &\le \frac1d\sum_{j=0}^{d-1}\big(r_j^2+(d-1-j)b_j^2\big),\\
 \max_{\|x\|=\|y\|=1}\|(\mu-\mu_0)(x,y)\|
 &\le r_{d-1}+\sum_{j=0}^{d-2}\sqrt{r_j^2+b_j^2},
\end{align*}
with $t=\varepsilon$ in Lemma~\ref{lem:round}. In particular, for
$\varepsilon\le1/16$ one has $\varepsilon<1/d$,
$\|\mu-\mu_0\|_F/d\le4\varepsilon$ and the second bound is at most $16\varepsilon$.
\end{theorem}

\begin{proof}
For $\varepsilon<1$ there are no zero divisors. The dimension conclusion
is Bott and Milnor's \cite[Corollary~1, p.~87]{BottMilnor1958}, and it
also follows from Adams's theorem. Fix a unit $a$ and put $L_a y=\mu(a,y)$.
For each unit $y$ the isomorphism $x\mapsto L_a^{-1}\mu(x,y)$ takes $a$
to $y$. Projecting the images of a basis of $a^\perp$ to $y^\perp$
gives $d-1$ independent tangent fields on $S^{d-1}$.
The upper bound $\rho(d)-1$ of Theorem~\ref{thm:setup:adams} forces $d\le\rho(d)$.
Write $d=u2^{4j+i}$ with $u$ odd and $0\le i\le3$.
If $u\ge3$ or $j\ge1$, then $d=u\,16^j2^i>8j+2^i=\rho(d)$. Hence $d\in\{1,2,4,8\}$.
At $\varepsilon=1$ the zero map works in every dimension.

For the distance estimates, embed the
slices $L_xy=\mu(x,y)$ in symmetric matrices
\[
 P(x)=\begin{pmatrix}0&L_x^*\\L_x&0\end{pmatrix}.
\]
The two diagonal blocks of $P(x)^2$ have the same eigenvalues, so the
hypothesis gives the required bound on both. Apply Lemma~\ref{lem:round}
with $(p,q)=(2d,d)$. Anticommutation with $\operatorname{diag}(I,-I)$
preserves the displayed form. The lower-left block of the resulting
pencil defines $\mu_0$. Since the pencil squares to $\|x\|^2 I$, $\mu_0$ multiplies lengths.
Doubling multiplies squared Frobenius norms by two and preserves operator norms. This proves both estimates.

For $\varepsilon\le1/16$ the first clause gives $d\le8$, so
$\varepsilon<1/d$, $t_j\le16\varepsilon/9\le1/9$,
$r_j\le0.52t_j$ and $b_j^2\le9t_j^2/8$. Substituting $d\le8$ gives
the stated constants.

Up to independent orthogonal changes in the
three spaces, $\mu_0$ is the usual product in the corresponding division
algebra. This is the equality case of the tensor norm bound applied
to $\ip{\mu_0(x,y)}z$, whose spectral norm is $1$ and Frobenius norm
is $d$ \cite[Proposition~6.10]{Tkachev2026}. For the reduction to the unital
case of Theorem~\ref{thm:setup:hurwitz}, see Console, Fino and Thorbergsson
\cite[\S2]{ConsoleFinoThorbergsson2013}.
\end{proof}
For $\varepsilon\le31/169$ the dimension restriction also has an
elementary proof without the theorems of Bott and Milnor or Adams, given in Appendix~\ref{app:formalization}.
 \section{Rigidity of Cartan's cubics}\label{sec:stab}

\subsection{Approximate Peirce splitting at a maximizer}\label{sec:split}
For Lemmas~\ref{lem:split} through~\ref{lem:product} take $n\ge4$,
$\|T\|_F^2=N=n(n+2)/2$ and $\delta=\delta(T)\le1/14$, so $r_T=1$.
At a unit maximizer $e$ of $f_T$, the eigenvalues of $T(e,\cdot)$ on $e^\perp$ lie near $1/2$ and $-1$, with spectral spaces $U$ and $V$, respectively.
On $e^\perp$ the only block of $T$ that need not be small has two arguments in $U$ and one in $V$.
It gives a pencil $P$ with $P(v)^2$ near $I$ for unit $v$. The two estimates on $P$ in \eqref{eq:two} yield a product without zero divisors and force $n\in\{5,8,14,26\}$ (Lemma~\ref{lem:product}).
For the smaller tolerance $\delta\le1/100$, an exact pencil near $P$ gives a Cartan cubic near $T$ (Theorem~\ref{thm:stab}).

The splitting replaces the identities in Tkachev's argument for exact
solutions of the cubic eikonal equation with inequalities
\cite[Proposition~2.1 and \S3, (3.1)--(3.8)]{Tkachev2010Eiconal}.
For a normalized Cartan cubic the $1/2$- and $-1$-eigenspaces form the
part of the Peirce decomposition perpendicular to the unit maximizer $e$.
This decomposition is the splitting into eigenspaces of multiplication
by the idempotent $e$ (so $T(e,e)=e$), as described by Tkachev
\cite[\S3, (3.5)]{Tkachev2010Eiconal}\,\cite[\S3.3, (42)]{Tkachev2019Spectral}
and by Nadirashvili, Tkachev and Vl\u{a}du\c{t}
\cite{NadirashviliTkachevVladut2014}. In the class studied by Fox and
Tkachev the slice $L=T(e,\cdot)$ at an idempotent $e$ satisfies
$(L+1)(2L-1)(2L+1)=0$ on $e^\perp$
\cite[Lemma~2.2]{FoxTkachevIdempotent2026}.

\leannote{stronger}{\leandecl{splitRule} allows $\delta(T)\le\delta\le1/14$ and includes existence of a unit maximizer.}
\begin{lemma}\label{lem:split}
Write $M_0=\sqrt{1+\delta}\le1.04$, and let $e$ be a unit maximizer of $f_T$.
Then $T(e,e)=ae$ with $a>0$ and $|a-1|\le0.51\delta$. The symmetric map
$T(e,\cdot)$ preserves $e^\perp$, and its restriction $A$, the tangent operator, satisfies
\begin{equation}\label{eq:tangent}
 \|2A^2+aA-I\|_{\op}\le3\delta,\qquad
 |T(Ay,y,y)|\le\delta\quad(\|y\|=1,\ y\perp e).
\end{equation}
Each eigenvalue of $A$ lies within $1.26\delta\le0.09$ of $1/2$ or of $-1$.
\end{lemma}
\begin{proof}
For unit $x,y$, polarization gives
$4\|T(x,y)\|\le M_0(\|x+y\|^2+\|x-y\|^2)=4M_0$.
At $e$, stationarity and oddness give $T(e,e)=ae$ with $a>0$.
Since $|a^2-1|\le\delta$, we have
$|a-1|\le\delta/(1+\sqrt{1-\delta})\le0.51\delta$. For unit $y\perp e$,
\[
 T(e\pm y,e\pm y)=ae+T(y,y)\pm2Ay .
\]
Polarization gives, for all $x,y$, and here with $x=e$,
\begin{align*}
 \tfrac12(\|T(x+y,x+y)\|^2+\|T(x-y,x-y)\|^2)&=\|T(x,x)+T(y,y)\|^2+4\|T(x,y)\|^2,\\
 \tfrac12(\|T(x+y,x+y)\|^2-\|T(x-y,x-y)\|^2)&=4\ip{T(x,x)+T(y,y)}{T(x,y)}.
\end{align*}
Apply $|\|T(x,x)\|^2-\|x\|^4|\le\delta\|x\|^4$ at $e+y,e-y,e,y$.
The half-sum minus the two squared norms at $e,y$ gives
$|4\|Ay\|^2+2a\ip{Ay}y-2|\le6\delta$.
Dividing by two and taking the supremum over unit $y$ gives the first bound in \eqref{eq:tangent}. The half-difference gives the second since $Ay\perp e$.
Each eigenvalue $\lambda$ satisfies
$|2(\lambda-1/2)(\lambda+1)|\le(3+0.51M_0)\delta$.
Let $d$ be its distance to the nearer root. Outside the interval between the roots the left side is at least $3d$.
Inside, it equals $2d(1.5-d)$, increasing for $0\le d\le0.75$.
Since $1.26\delta\le0.09$ and $2(1.26)(1.5-0.09)>3+0.51M_0$, either case rules out $d>1.26\delta$.
\end{proof}

In this section $A$ is the tangent operator, not the potential of Section~\ref{sec:setup:flow}.
Let $U,V$ be the spectral spaces of $A$ near $1/2,-1$ respectively, of
dimensions $p,q$.

\leannote{formal}{\leandecl{splitRule}.}
\begin{lemma}\label{lem:trace}
One has
\begin{equation}\label{eq:trace}
 \|h(T)\|\le\sqrt{n(n+2)\delta}<n/3 .
\end{equation}
Consequently $p>0$.
\end{lemma}
\begin{proof}
By \eqref{eq:mean}, $\|h(T)\|^2/[n(n+2)]=8\E V_T-1\le\delta$. If $p=0$, then
$|\ip{h(T)}e|\ge0.91(n-1)-1.04>n/3$, since $\ip{h(T)}e=a+\tr A$.
\end{proof}

\subsection{Block estimates and the symmetric pencil}\label{sec:mixed}
For a block of a trilinear form write $\|\cdot\|_\times$ for its
supremum in absolute value on three independent unit arguments. This is the spectral norm used in Section~\ref{sec:intro:known}.
A block with a zero-dimensional factor has norm zero.
For symmetric forms the following is a theorem of Banach
\cite[\S3, Hilfssatz~2]{Banach1938}.
\leannote{formal}{\leandecl{abs_apply_le_diagSup}, \leandecl{exists_unit_apply_eq_diagSup}, proved in the development.}
\begin{quoted}[Banach]\label{lem:banach}
For a symmetric trilinear form $T$, the norm $\|\cdot\|_\times$ is the maximum of $|T(x,x,x)|$ over unit vectors $x$.
\end{quoted}

Apply Theorem~\ref{lem:banach} on $e^\perp$ to the symmetrization
$\tfrac13\big(T(Ax,y,z)+T(x,Ay,z)+T(x,y,Az)\big)$ of $T(A\cdot,\cdot,\cdot)$. By \eqref{eq:tangent} its norm is at most
$\delta$. Since $A$ preserves $U$ and $V$, replacing it by
$A_0=\frac12 I_U\oplus(-I_V)$ introduces no other blocks.
The error on each block is at most $1.26\delta$ times its norm in $T$.
The multipliers on $UUU,UUV,UVV,VVV$
are respectively $1/2,0,-1/2,-1$, the mean of the three eigenvalues of $A_0$ on the block.
Since $1.26\delta\le0.09$, a multiplier of absolute value $c>0$ bounds the block norm by $\delta/(c-0.09)$.
Since $1/0.41<2.5$ and $1/0.91<1.1$,
\begin{equation}\label{eq:blocks}
 \|T_{UUU}\|_\times,\ \|T_{UVV}\|_\times\le2.5\delta,\qquad
 \|T_{VVV}\|_\times\le1.1\delta .
\end{equation}
The remaining block $UUV$ defines a symmetric pencil on $U$ by
\begin{equation}\label{eq:pencil}
 \ip{P(v)u}w=2T(u,w,v)/\sqrt3\qquad(v\in V).
\end{equation}

\leannote{formal}{\leandecl{pencilRule}, with \leandecl{blocksRule} for \eqref{eq:blocks}.}
\begin{lemma}\label{lem:pencil}
One has $q\ge2$. For unit $u\in U$, $v\in V$ and any orthonormal
basis $(v_i)$ of $V$,
\begin{equation}\label{eq:two}
 \|P(v)^2-I\|_{\op}\le5\delta,\qquad
 \sum_i\ip{P(v_i)u}u^2>\tfrac23 .
\end{equation}
\end{lemma}

\begin{proof}
For any unit $u\in U$ the components of $T(u,u)$ along $e$ and $U$
have norms at most $0.59$ and $2.5\delta<0.18$. It follows that
\begin{equation}\label{eq:second}
 \|\operatorname{proj}_V T(u,u)\|^2
 \ge 1-\delta-0.59^2-0.18^2>0.72^2 .
\end{equation}
Thus $q\ne0$. By \eqref{eq:pencil} the sum in \eqref{eq:two} is $4/3$ times this squared norm, hence exceeds $2/3$.
If $q=1$, choose a unit vector $v$ spanning $V$.
Since $\dim U=n-2\ge2$, the unit sphere of $U$ is connected,
so the nonvanishing $T(u,u,v)$ has constant sign there.
Choose the sign of $v$ so that $T(u,u,v)>0$, hence
$T(u,u,v)>0.72$ by \eqref{eq:second}.
Taking the trace in the direction $v$, with $T(e,e,v)=0$ and
$T(v,v,v)\ge-1.1\delta$ by \eqref{eq:blocks}, gives
\[
 \|h(T)\|\ \ge\ \ip{h(T)}v\ >\ 0.72(n-2)-1.1\delta\ >\ \frac n3 .
\]
At $n=4$ and $\delta=1/14$ the last comparison is $953/700=1.3614\ldots>4/3$, and its
margin increases with $n$. This contradicts \eqref{eq:trace}, so $q\ge2$.

In the components along $e,U,V$ respectively, the preceding bounds give
\[
 \left|\ip{T(u,u)}{T(v,v)}+\tfrac12\right|
 \le \big[1.26(M_0+1/2)+2.5^2\delta+1.1M_0\big]\delta
 \le 3.54\delta.
\]
For the first term replace $\ip{Au}u$ by $1/2$, using $|\ip{Av}v|\le M_0$, then replace $\ip{Av}v$ by $-1$. Both $U$ components have norm at most $2.5\delta$, and the $V$ components have norms at most $M_0$ and $1.1\delta$, respectively. Averaging the errors at $u\pm v$ gives
\[
 \left|2\ip{T(u,u)}{T(v,v)}+4\|T(u,v)\|^2-2\right|\le6\delta .
\]
The $e$ component $\ip{Au}v$ of $T(u,v)$ vanishes, so \eqref{eq:pencil} gives
$4\|T(u,v)\|^2=3\|P(v)u\|^2+4\|\operatorname{proj}_VT(u,v)\|^2$, where the last norm is at most $2.5\delta$ by \eqref{eq:blocks}.
It follows that
\[
 3\big|\|P(v)u\|^2-1\big|
 \le (6+2\cdot3.54+4\cdot2.5^2\delta)\delta\le15\delta .
\]
Since $P(v)$ is symmetric, taking the supremum over unit $u$ gives
$\|P(v)^2-I\|_{\op}\le5\delta$.
\end{proof}

\subsection{A nearly length-multiplying product fixes the dimension}\label{sec:product}
Cartan extracted a length-multiplying bilinear map from the exact cubic
\cite[Part~I, \S I, no.~4, (14), p.~339]{Cartan1939Isoparametric}.
\leannote{route}{\leandecl{hidden_product} uses the sharper pencil bounds of \leandecl{sharpPencilRule} and up to five sign and projection steps (\leandecl{pencil_dim}) to get $m\in\{1,2,4,8\}$. See Appendix~\ref{app:formalization}.}
\begin{lemma}\label{lem:product}
Set $\eta=5\delta$. For a unit $v_0\in V$ let $U=U_+\oplus U_-$ be the
sign spaces of $P(v_0)$, let $Z=V\cap v_0^\perp$, and for $z\in Z$ let
$L_z\colon U_+\to U_-$ be the lower-left block of $P(z)$. Then
$\dim U_\pm=\dim Z=m=p/2$ and $q=m+1$. The product $(z,x)\mapsto L_zx$
on $Z\times U_+$ satisfies the hypothesis of Theorem~\ref{thm:tolerant} with $\varepsilon$ at most
\[
 \frac{5\delta}{1-5\delta}\le\frac59 .
\]
Consequently $m\in\{1,2,4,8\}$ and $n=1+p+q=3m+2\in\{5,8,14,26\}$.
\end{lemma}
\begin{proof}
Write $P(z)=D_z+H_z$ in the splitting into positive and negative spectral spaces of $P(v_0)$, with
$D_z$ block diagonal and $H_z$ off-diagonal.
For unit $z\in Z$, testing \eqref{eq:two} at $(v_0\pm z)/\sqrt2$ gives
$\|P(v_0)P(z)+P(z)P(v_0)\|_{\op}\le2\eta$.
The first step in the proof of Lemma~\ref{lem:round} uses only $\eta<1$ and gives
$\|D_z\|_{\op}\le b=\eta/\sqrt{1-\eta}$ and $\|H_z^2-I\|_{\op}\le\eta/(1-\eta)\le5/9$. Since $q\ge2$,
there is a unit $z\in Z$, and its invertible $H_z$ exchanges the
sign spaces. Thus both have dimension $m=p/2$.
For unit $z\in Z$ and unit $x\in U_+$ the two terms in $P(z)x=D_zx+L_zx$ lie in opposite sign spaces, so
\begin{equation}\label{eq:almost}
 1-\frac{\eta}{1-\eta}=1-\eta-b^2
 \ \le\ \|L_zx\|^2\ \le\ 1+\eta .
\end{equation}
For fixed unit $x$ this makes $z\mapsto L_zx$ injective, giving $\dim Z\le m$.
Theorem~\ref{thm:tolerant} requires equality.

If the image of $z\mapsto L_zx$ were a proper subspace of $U_-$, choose a unit $y\in U_-$ perpendicular to it and set $u=(x+y)/\sqrt2$.
For $z\in Z$ the cross term $\ip{L_zx}y$ vanishes, so
$\ip{P(z)u}u=\ip{D_zu}u$.
Taking the supremum over unit $z$ shows that the restriction of the functional $v\mapsto\ip{P(v)u}u$ to $Z$ has norm at most $b$.
At $v_0$ the Rayleigh quotients on $x$ and $y$ have opposite signs and magnitudes in
$[\sqrt{1-\eta},\sqrt{1+\eta}]$. Hence
\[
 |\ip{P(v_0)u}u|
 \le\tfrac12(\sqrt{1+\eta}-\sqrt{1-\eta})\le1-\sqrt{1-\eta}.
\]
The sum in \eqref{eq:two} is the squared norm of this functional on
$V=\R v_0\oplus Z$. Adding the two squared bounds and using $\eta\le5/14<0.36$ gives
\[
 \sum_i\ip{P(v_i)u}u^2\le(1-\sqrt{1-\eta})^2+b^2\le0.2^2+0.45^2<1/4,
\]
contradicting the lower bound $2/3$ in \eqref{eq:two}.
Thus the map is onto, $\dim Z=m$ and $q=m+1$.

The product $(z,x)\mapsto L_zx$ now has three spaces of the same
dimension. By \eqref{eq:almost}, Theorem~\ref{thm:tolerant} applies with
$\varepsilon=5\delta/(1-5\delta)\le5/9$ and gives $m\in\{1,2,4,8\}$.
\end{proof}

\leannote{route}{\leandecl{gap_theorem}, including a minimizer in each displayed dimension: the dimension step of Lemma~\ref{lem:product}, instead of Adams's theorem.}
\begin{theorem}\label{thm:gap}
Outside the four Cartan dimensions the smallest value of $\delta$ is
\begin{equation}\label{eq:gapdim}
 \inf_{\substack{n\ge3\\ n\notin\{5,8,14,26\}}}
 \ \min_{T\ne0}\delta(T)=\frac1{14}.
\end{equation}
The minimum over $T$ is attained in each displayed dimension.
Only the cubic $s^3-3s\|y\|^2$ in three variables attains $1/14$, up to scale
and orthogonal change of variables.
\end{theorem}
\begin{proof}
Example~\ref{ex:reducible} and Proposition~\ref{prop:ternary} give the minimum and its unique
orbit in dimension three. For $n\ge4$, replacing $T$ by $T/\sqrt{r_T}$
preserves $\delta$ and sets $\|T\|_F^2=N$. If $\delta\le1/14$,
Lemma~\ref{lem:product} then forces a Cartan dimension. Continuity
on the compact normalized sphere gives a minimum in each dimension.
\end{proof}

\subsection{Normal form and the distance to Cartan's cubics}\label{sec:roundcubic}
An exact pencil is turned back into a Cartan cubic by the normal form \eqref{eq:normalform} of
the splitting at a maximizer.
\leannote{formal}{\leandecl{exactCubicRule}, \leandecl{ExactCubic.normalFormCubic_mem_orbit}.}
\begin{lemma}\label{lem:normalform}
Let $U,V$ be Euclidean spaces of dimensions $2m,m+1$ with $m>0$,
and put $n=3m+2$. For a linear pencil $Q$ of symmetric operators on
$U$ with $Q(v)^2=\|v\|^2I$, define the symmetric trilinear form $C$ on
the orthogonal sum $\R\oplus U\oplus V$ by its diagonal
\begin{equation}\label{eq:normalform}
 f_C(s,u,v)=s^3+3s(\|u\|^2/2-\|v\|^2)
            +\frac{3\sqrt3}2\ip{Q(v)u}u.
\end{equation}
Then $C\in\On$.
\end{lemma}
\begin{proof}
Choose an orthonormal basis $(v_1,\ldots,v_{m+1})$ of $V$ and
write $Q_i=Q(v_i)$. In the sign splitting of $Q_1$, all other
generators interchange the two eigenspaces by anticommutation.
Being invertible, they force both dimensions to equal $m$.
Their lower-left blocks satisfy $B_i^*B_j+B_j^*B_i=2\delta_{ij}I$
for $i,j>1$. For any unit $x$ in the positive space, the $m$ vectors
$B_i x$ thus form an orthonormal basis of the negative space.
Parseval's identity and homogeneity give, for arbitrary $u=(x,y)$,
\[
 \sum_i\ip{Q_iu}u^2=(\|x\|^2-\|y\|^2)^2+4\|x\|^2\|y\|^2=\|u\|^4.
\]
The vector square at $(s,u,v)$ is
\[
 \left(s^2+\tfrac12\|u\|^2-\|v\|^2,\quad
 su+\sqrt3 Q(v)u,\quad -2sv+\tfrac{\sqrt3}{2}(\ip{Q_i u}u)_i\right).
\]
In its squared norm the terms $\pm2\sqrt3\,s\ip{Q(v)u}u$ cancel. Using $Q(v)^2=\|v\|^2 I$ and the preceding sum of squares gives $(s^2+\|u\|^2+\|v\|^2)^2$. In the trace vector, the first component is $1+m-(m+1)=0$, and each $\tr Q_i$ vanishes because conjugation by another generator negates $Q_i$. Thus $f_C$ is
harmonic and satisfies $\|\nabla f_C(x)\|^2=9\|x\|^4$.
Theorem~\ref{thm:setup:cartan} gives $C\in\On$.
\end{proof}

\begin{remark}\label{rem:veronese}
Let $C\in\On$ and let $e$ be a unit maximizer of $f_C$. Lemmas~\ref{lem:split}
and \ref{lem:product} at $\delta=0$ give $a=1$, with eigenvalue $1/2$
on $U$ of dimension $2m$ and $-1$ on $V$ of dimension $m+1$.
Tkachev obtained this splitting for the exact cubics
\cite[proof of Proposition~3.5, (49)]{Tkachev2019Spectral}.

For their class of cubics, Fox and Tkachev show that the unit maximizers
form a compact real analytic submanifold and show that the tangent
space at an idempotent maximizer $e$ is the $1/2$-eigenspace of
$T(e,\cdot)$ on $e^\perp$
\cite[Theorems~A and B(i)--(ii)]{FoxTkachevIdempotent2026}.
For the normalized Cartan cubics the maximizers themselves are
idempotents. Hence $U$ and $V$ are the tangent and normal spaces in
the sphere, and the spherical Hessian $6A-3I$ is zero on $U$ and
$-9I$ on $V$. There is no $-1/2$ eigenspace. The maximum sets are
focal submanifolds of Cartan's isoparametric families, given by the
standard Veronese embeddings of the projective planes over $\R$,
$\C$, $\HH$ and $\OO$. Fox and Tkachev \cite[\S4]{FoxTkachevIdempotent2026}
credit Cartan \cite[pp.~342--359]{Cartan1939Isoparametric} and
Nadirashvili, Tkachev and Vl\u{a}du\c{t}
\cite{NadirashviliTkachevVladut2014}. For focal submanifolds in general,
see M\"unzner \cite{Munzner1980,Munzner1981} and Cecil and Ryan
\cite{CecilRyan2015}.

The pencil sends each normal vector $v\in V$ to the symmetric operator
$P(v)$ on the tangent space $U$. In the sign splitting of $P(v_1)$ the
other $m$ generators give a length-multiplying bilinear map
$\R^m\times\R^m\to\R^m$. Tkachev's normalization
\cite[proof of Proposition~6.10]{Tkachev2026} and Hurwitz's theorem
(Theorem~\ref{thm:setup:hurwitz}) identify this product with multiplication in $\R$, $\C$, $\HH$ or $\OO$ up to separate
linear isometries of its two input spaces and its output space.
\end{remark}

The quantities of this section are collected here, with their bounds for $T$ under the hypotheses of Section~\ref{sec:split} and their values for the normal form. For \eqref{eq:normalform}, $P=Q$ and $e=(1,0,0)$, a unit maximizer since $f_C(e)=1$ and $\|C(x,x)\|=\|x\|^2$.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}*{4}{l}@{}}
\toprule
Quantity & For $T$ & By & For \eqref{eq:normalform}\\
\midrule
$a$, where $T(e,e)=ae$ & within $0.51\delta$ of $1$ & Lemma~\ref{lem:split} & $1$\\
eigenvalues of $T(e,\cdot)$ on $U$; $V$ & within $1.26\delta$ of $\frac12$; $-1$ & Lemma~\ref{lem:split} & $\frac12$; $-1$\\
norm $\|\cdot\|_\times$ on $UUU$, $UVV$; $VVV$ & at most $2.5\delta$; $1.1\delta$ & \eqref{eq:blocks} & $0$; $0$\\
$\|P(v)^2-I\|_{\op}$ for unit $v\in V$ & at most $5\delta$ & \eqref{eq:two} & $0$\\
\bottomrule
\end{tabular}
\end{center}

\leannote{route}{\leandecl{stab_theorem}: the dimension step of Lemma~\ref{lem:product} and a uniform factor $12/11$ in the bound for the distance from $P$ to $Q$.}
\begin{theorem}\label{thm:stab}
Let $n\ge3$ and $T\in\Sym^3(\R^n)$ nonzero. If $\delta(T)\le 1/100$, then
$n\in\{5,8,14,26\}$ and
\[
 \min_{C\in\On}\|T-\sqrt{r_T}\,C\|_F
       \ \le\ 13\,\delta(T)\,\|T\|_F .
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:gap} puts $n$ in the four Cartan dimensions.
Replace $T$ by $T/\sqrt{r_T}$, so $\|T\|_F^2=N$ and $\delta$ is unchanged.
By Lemma~\ref{lem:product}, $p=2m$ and $q=m+1\le9$.
In \eqref{eq:two} the pencil error is at most $t=5\delta\le1/20<1/q$.
Lemma~\ref{lem:round} therefore supplies an exact pencil $Q$, and
Lemma~\ref{lem:normalform} gives $C\in\On$ by \eqref{eq:normalform}.
Let $S$ consist of the $UUU,UVV,VVV$ blocks, including all permutations.
Orthogonality of the blocks gives the identity, valid for any pencil $Q$
of symmetric operators,
\begin{equation}\label{eq:costcubic}
 \|T-C\|_F^2=(a-1)^2+3\|A-A_0\|_F^2+\|S\|_F^2
                  +\tfrac94\sum_i\|P(v_i)-Q_i\|_F^2 .
\end{equation}
Here $A_0=\frac12 I_U\oplus(-I_V)$ and $9/4=3(\sqrt3/2)^2$ counts three copies of $UUV$.

For $S$, fix two indices and sum over the third using \eqref{eq:blocks}. Fixing both $V$ indices in each order of $UVV$ gives $3q^2$ such sums. Thus
$\|S\|_F^2\le[(p^2+3q^2)2.5^2+q^2\,1.1^2]\delta^2$.
For the pencil term the sum in \eqref{eq:cost} uses
$t_j=t/(1-jt)\le100\delta/(20-j)\le1/12$, so $r_j\le0.52t_j$ and
$b_j^2=t_j^2/(1-t_j)\le t_j^2(20-j)/(19-j)$.
Substitution gives $\|T-C\|_F^2\le B_m\delta^2$, where
\begin{align*}
 B_m={}&0.51^2+3(n-1)1.26^2+(p^2+3q^2)2.5^2+q^2\,1.1^2\\
 &+\frac{9p}4\sum_{j=0}^{q-1}\left(\frac{100}{20-j}\right)^2
 \left(0.52^2+(q-1-j)\frac{20-j}{19-j}\right).
\end{align*}
With $p=2m$ and $q=m+1$, the four bounds are
$B_1<307$, $B_2<1254$, $B_4<7039$ and $B_8<53079$. Each bound is below $13^2 N$.
Restoring scale proves the estimate.
\end{proof}

\leannote{route}{\leandecl{rigidity_corollary}: the dimension step of Lemma~\ref{lem:product}, instead of Adams's theorem.}
\begin{corollary}\label{cor:rigidity}
For every $n\ge3$ and nonzero $T\in\Sym^3(\R^n)$,
\[
 \delta(T)\ \ge\ \frac1{100}\,\frac{\dist_F(T,\Cn)}{\|T\|_F}.
\]
\end{corollary}
\begin{proof}
For $\delta(T)\le1/100$ this is Theorem~\ref{thm:stab}. For $\delta>1/100$
use $0\in\Cn$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Multiplying the bound in Proposition~\ref{prop:floor} by eight gives
\eqref{eq:A:floor} with its equality case. Theorem~\ref{thm:gap} proves
\eqref{eq:A:gap}. Corollary~\ref{cor:rigidity} gives \eqref{eq:A}
with $c=1/100$.
\end{proof}

\begin{remark}\label{rem:constant}
Corollary~\ref{cor:rigidity} and the ternary example put the optimal constant in \eqref{eq:A} in $[1/100,1/14]$.
The gap $1/14$ in \eqref{eq:gapdim} is attained only in dimension three. For $n\ge4$ outside the Cartan dimensions the minimum is strictly larger. Theorem~\ref{thm:stab} gives an approximation by a Cartan cubic of the same strength when $\delta(T)\le1/100$.
\end{remark}

\subsection{Five planes and two fields}\label{sec:five}
\leannote{formal}{\leandecl{finrank_eq_twentySix_of_five_closedPlanes}, using the quaternionic results on closed planes, mutually unbiased bases and the four-basis bound from a dependency.}
\begin{corollary}[Five planes]\label{cor:fiveplanes}
Let $T$ be a nonzero cubic with $\delta(T)=0$. If five mutually
orthogonal two-planes $W_i$ satisfy $T(x,x)\in W_i$ for $x\in W_i$,
then $n=26$ and $T/\sqrt{r_T}\in\mathcal O_{26}$.
\end{corollary}

\begin{proof}
The five planes span ten dimensions. Since $\delta(T)=0$,
Proposition~\ref{prop:floor} gives $T\in\Cn$, leaving $n=14,26$.
Lemma~\ref{lem:cartan-sphere} fixes the normalization of the orbit,
and oddness gives $-\On=\On$. Thus $C=T/\sqrt{r_T}$ belongs to $\On$
and preserves the same planes under its vector square.

Suppose $n=14$. After the orthogonal change of variables taking $C$
to the cubic of Definition~\ref{def:cone}, its vector square is $\sqrt6$ times the traceless
quaternionic Jordan square by Lemma~\ref{lem:cartan-sphere}. On the unit
circle of any of the planes $W$, oddness gives a zero $x$ of $f_C$.
Then $x,C(x,x)$ are orthonormal in $W$. They diagonalize in the same
quaternionic basis because $C(x,x)$ is a polynomial in $x$. Hence $W$
is the traceless diagonal plane for this basis, as in earlier work of
the author \cite[main paper, Proposition~4.1 and Lemma~5.1(iii)]{OwnCartanPlanes2026}.
For rank-one projections $\Pi,\Pi'$ from different bases, orthogonality says
$\tr((\Pi-I/3)\circ(\Pi'-I/3))=0$, so the squared modulus of the
inner product of the corresponding basis vectors is $1/3$. The five bases of $\HH^3$ would
be mutually unbiased, contradicting the author's bound of four
\cite[Theorem~7]{OwnMUB2026}.
\end{proof}

In dimension $26$ the Cartan cubic has thirteen terms
$\operatorname{Re}z_i^3$ on mutually orthogonal planes and $52$
mixed terms, each involving three distinct planes, in the expansion
given in earlier work of the author
\cite[main paper, Proposition~6.3, (6.4)]{OwnCartanPlanes2026}.
Its vector square preserves each of the thirteen planes, so any
five of them satisfy the hypotheses of Corollary~\ref{cor:fiveplanes}.
The corollary does not assert that five given planes with this property
are among thirteen planes of such an expansion.

\begin{remark}[Two fields]\label{rem:binary}
The peak and distance bounds extend to $n=2$ with the orbit of
$\operatorname{Re} z^3$ and the cone of its real multiples. Normalize
$\|T\|_F^2=4$ and identify the plane with $\mathbb C$. Subtracting
the trace part gives, for complex $w$ and trace vector $h$,
\[
 T(z,z)=w\bar z^2+\tfrac12 h|z|^2+\tfrac14\bar h z^2,
 \qquad 4|w|^2+\tfrac34|h|^2=4 .
\]
The trace part is $(h\|x\|^2+2\ip{h}x\,x)/4$ in real coordinates,
and the remaining cubic is harmonic. The mean of $\|T(z,z)\|^2$ on the
unit circle is $1+|h|^2/8$. Thus the peak of $\|T(z,z)\|^2$ is at least $1$, with equality
only if $h=0$. Then $|w|=1$ and a rotation gives $\operatorname{Re}z^3$,
which attains the bound.

For $|z|=1$ the average of $\|T(z,z)\|^2$ and $\|T(iz,iz)\|^2$ is
\[
  1+|h|^2/8+\tfrac12\operatorname{Re}(wh\,\overline{z^4}).
\]
Its maximum is at most $1+\delta$, giving $|wh|\le2\delta$. If
$\delta\le1/100$, the formula for the mean gives $|w|^2\ge1-3\delta/2$.
Replacing $w$ by $w/|w|$ and $h$ by zero costs squared distance
$8(1-|w|)=3|h|^2/[2(1+|w|)]\le16\delta^2$.
Restoring scale bounds the distance to the cone by
$2\delta(T)\|T\|_F$ in this range. For larger deviation, comparison
with the origin gives \eqref{eq:A} with $c=1/100$.
\end{remark}
 \section{The one-loop Wess--Zumino flow}\label{sec:flow}
The estimates apply to arbitrary real symmetric couplings in the one-loop
equation of Section~\ref{sec:setup:flow}.
The distance and convergence estimates assume $n\ge3$.

Recall from Definition~\ref{def:defect} and \eqref{eq:setup:A}--\eqref{eq:setup:X} that $N=n(n+2)/2$, $k^2=2/(n+10)$ and $A_*=-Nk^2/8$.
For $\kappa\ne0$ the shape $\hat\kappa$ has squared norm $N$, and
$X(\kappa)=\tfrac43(A_4(\hat\kappa)-N/(8k^2))$.
Put
\[
 b_0=\tfrac1{14},\qquad
 g_n(x)=\frac{3x}{(n+10)^2+24x(n+10)/[n(n+2)]}.
\]
In Proposition~\ref{prop:gap}, $g_n(X)$ is a lower bound for $A-A_*$ in terms of $X$.

\Needspace{12\baselineskip}
\subsection{Constant energy persists only for Cartan's cubics}\label{sec:round-flow}
\leannote{route}{\leandecl{round_flow} also uses Tkachev's classification from cartan-cubic-planes. Lean derives the formula for the right-hand side of the flow equation for every cubic of constant spherical energy in \leandecl{RoundFlow.cubicForm_rescaledField_of_round}.}
\begin{proposition}\label{prop:round-flow}
Let $n\ge3$ and let $\kappa\ne0$ follow the one-loop equation.
At a time $s$ at which $V_\kappa$ is constant on the unit sphere, the
following are equivalent.
\begin{enumerate}
\item The derivative of $V_\kappa$ along the flow is constant on the unit sphere.
\item $h(\kappa)=0$.
\item $\kappa\in\Cn$.
\end{enumerate}
In this case every solution on the forward half-line starting at $\kappa$
stays on the open ray $\{c\kappa:c>0\}$ of Cartan cubics.
\end{proposition}

\begin{proof}
At the given time write $\kappa=aC$ with $a>0$ and
$\|C(x,x)\|^2=\|x\|^4$. By Theorem~\ref{thm:setup:cartan}, applied to
$f_C$ with $\nabla f_C=3C(x,x)$,
up to orthogonal coordinates $C$ is Cartan or has diagonal
$f_n$ of Example~\ref{ex:reducible}. Their trace vectors are zero and
$(2-n)e_1$, respectively, by Lemma~\ref{lem:cartan-sphere} and that example.

For Cartan $C$, the point $kC$ minimizes $A$ by Lemma~\ref{lem:squares},
so it is stationary, as in earlier work of the author
\cite[companion, Proposition~A.5(a)]{OwnCartanPlanes2026}.
Homogeneity of $\nabla A_4$ gives
$-\nabla A(aC)=\tfrac a2(1-a^2/k^2)C$.
The resulting scalar solution satisfies
$a(s)^{-2}=k^{-2}+(a(0)^{-2}-k^{-2})e^{-s}$.
It stays positive for $s\ge0$, so uniqueness for the polynomial vector
field gives the ray assertion and item~1.

For $f_n$, the slices are $C_1=\operatorname{diag}(1,-1,\ldots,-1)$
and $C_j=-(E_{1j}+E_{j1})$ for $j>1$, with $E_{ij}$ the matrix units. Thus
$M(C)=\operatorname{diag}(n,2,\ldots,2)$,
$\tr C_1^3=2-n$ and $\tr(C_1C_j^2)=0$.
The component equation of Section~\ref{sec:setup:flow} gives
the rates $p=\dot\kappa_{111}/\kappa_{111}$ and
$q=\dot\kappa_{1jj}/\kappa_{1jj}$ for $j>1$,
\[
  2p=1+(n-8)a^2,\qquad 2q=1-(n+4)a^2 .
\]
Invariance under sign changes and permutations of the last $n-1$
coordinates leaves only these two types of entries in $\dot\kappa$.
Since $C(e_1,e_1)=e_1$ and $C(e_j,e_j)=-e_1$, the rates $2p$ and $2q$ are
the logarithmic derivatives of the equal positive energies at $e_1$ and $e_j$.
Their difference $2(n-2)a^2$ is positive, excluding item~1. Items~2
and~3 fail as well, since $h(C)\ne0$.
\end{proof}
For $\kappa=aC$ in either case the component equations give
\begin{equation}\label{eq:round-flow}
 \dot f_\kappa(x)=
 \left(\frac a2-\frac{n+10}4a^3\right)f_C(x)
 -\frac34a^3 \|x\|^2\ip{h(C)}x .
\end{equation}

\begin{remark}\label{rem:round-axis}
Let $n\ge2$ and $\kappa=aC$ with $a\ne0$, where
$f_C(x)=x_1^3-3x_1\sum_{j>1}x_j^2$. Set $z=x_1^2$ on the unit sphere.
The component calculation for $f_n$ in Proposition~\ref{prop:round-flow}
also applies at $n=2$ and for either sign of $a$. The rates $p,q$, or
\eqref{eq:round-flow}, give the logarithmic derivative $2q+2(p-q)z(2z-1)$, or
\[
 1-\tfrac12(n+10)a^2+(n-2)a^2(4z^2-2z-\tfrac12).
\]
The maximum at $z=1$ minus the minimum at $z=1/4$ is $9(n-2)a^2/4$.
In particular, the energy of the cubic $f_3$ of Example~\ref{ex:reducible}
varies on the sphere to first order.
\end{remark}

\subsection{A sum of squares and a gap for the potential}\label{sec:flow:squares}
Let $F(Y)$ and $R$ be the symmetric coefficient tensors of
$\|Y(x,x)\|^2$ and $\|x\|^4$ from \eqref{eq:setup:FRP}. Put $l=(n+2)/2$
and use the direct sum of the Frobenius norms for
\[
 E(Y)=\left(F(Y)-R,\ \frac{M(Y)-lI}{\sqrt6},\
                       \sqrt{\tfrac23}\,h(Y)\right).
\]

\leannote{route}{\leandecl{norm_residual_sq}, \leandecl{norm_residual_sq_eq_aFunction}, \leandecl{floorA_le_aFunction}, \leandecl{aFunction_eq_floorA_iff}, \leandecl{norm_residual_sq_eq_X}, \leandecl{squares_chain}. Lean checks the contractions directly.}
\begin{lemma}\label{lem:squares}
For every cubic $Y\in\Sym^3(\R^n)$,
\begin{align}
 \|E(Y)\|^2
 &=\tfrac43 A_4(Y)-\tfrac{n+10}{6}\|Y\|_F^2
                       +\tfrac{n(n+2)(n+10)}{24}\notag\\
 &=\frac4{3k^4}\big(A(kY)-A_*\big).\label{eq:ambient}
\end{align}
For $n\ge3$ the potential is bounded below by $A_*$, with equality
exactly on $k\On$. On $\|T\|_F^2=N$ one has $\|E(T)\|^2=X(T)$
and
\begin{equation}\label{eq:Xbound}
 \delta(T)\le\|F(T)-R\|_F\le\sqrt{X(T)} ,
\end{equation}
with equality between the endpoints exactly when $X(T)=0$.
\end{lemma}

\begin{proof}
Expanding the pairings gives $3\|F(Y)\|_F^2=\tr M^2+2\mathcal P$: the
three products of a pairing with itself each give $\tr M^2$, and the six products of two different pairings each give
$\mathcal P$. By \eqref{eq:setup:A}, $A_4(Y)=\tfrac38\tr M^2+\tfrac12\mathcal P$.
Hence $4A_4(Y)/3=\|F(Y)\|_F^2+\|M(Y)\|_F^2/6$, as in
earlier work of the author \cite[companion, (8.2)]{OwnCartanPlanes2026},
where, in the notation of that paper, $S=3F$ and $\mathcal K=M$. Double contraction gives
\[
  3\ip{F(Y)}R=2\|Y\|_F^2+\|h(Y)\|^2,\qquad 3\|R\|_F^2=n(n+2).
\]
In $\|E(Y)\|^2$ the term $2\|h(Y)\|^2/3$ cancels the trace term in $-2\ip{F(Y)}R$, giving \eqref{eq:ambient}, the sum of squares before
the harmonic decomposition in the earlier result
\cite[companion, Proposition~8.5(a)]{OwnCartanPlanes2026}.
At equality $E(Y)=0$ gives $h(Y)=0$ and $F(Y)=R$. Thus $Y\in\On$ for $n\ge3$ by Theorem~\ref{thm:setup:cartan},
since $\Delta f_Y(x)=6\ip{h(Y)}x$ and $\nabla f_Y(x)=3Y(x,x)$.
Conversely, Lemma~\ref{lem:cartan-sphere} gives $h(Y)=0$ and $F(Y)=R$
on $\On$. Contracting two indices gives $2M(Y)=(n+2)I$ and hence
$E(Y)=0$.

On $\|T\|_F^2=N$, \eqref{eq:ambient} gives $\|E(T)\|^2=X(T)$.
Testing $F(T)-R$ on unit tensors $x^{\otimes4}$ gives \eqref{eq:Xbound}.
If $\delta(T)=\sqrt{X(T)}>0$, then $h(T)=0$ and equality in
Cauchy--Schwarz forces $F(T)-R=\lambda x^{\otimes4}$ for a unit $x$
and $\lambda\ne0$. Double contraction gives $\lambda$ on the right
and $\ip{F(T)-R}R=(2N-n(n+2))/3=0$ on the left, a contradiction.
\end{proof}

\leannote{route}{\leandecl{gap_proposition}: the dimension step of Lemma~\ref{lem:product}, instead of Adams's theorem.}
\begin{proposition}\label{prop:gap}
Let $n\ge3$, put $\nu=\|\kappa\|_F^2$, $\nu_*=Nk^2$ and
$\alpha_n=1/(8\nu_*)$. For $\kappa\ne0$,
\begin{equation}\label{eq:scale}
 A(\kappa)-A_*=\alpha_n(\nu-\nu_*)^2+
      \frac{3X(\kappa)}{n^2(n+2)^2}\nu^2 .
\end{equation}
If $X(\kappa)\le b_0^2$ for some $\kappa\ne0$, then $n\in\{5,8,14,26\}$.
If $n\notin\{5,8,14,26\}$, then $X(\kappa)>b_0^2$ for every
$\kappa\ne0$, and for every $\kappa$, including $\kappa=0$,
\[
 A(\kappa)-A_*>g_n(b_0^2)>\frac{1}{66(n+10)^2}.
\]
\end{proposition}

\begin{proof}
By \eqref{eq:Xbound}, $\delta(\hat\kappa)\le\sqrt X$, strictly if $X>0$.
Thus $X\le b_0^2$ entails $\delta(\hat\kappa)<1/14$, so Theorem~\ref{thm:gap} gives $n\in\{5,8,14,26\}$.

At fixed shape, $A_4(\kappa)=(\nu/N)^2 A_4(\hat\kappa)$ by homogeneity.
Substitution in \eqref{eq:setup:A} and use of \eqref{eq:setup:X} give \eqref{eq:scale}.
Put $\sigma=3X/[n^2(n+2)^2]$. Completing the square in $\nu$
gives a minimum of $\alpha_n\sigma\nu_*^2/(\alpha_n+\sigma)=g_n(X)$
at $\nu=\alpha_n\nu_*/(\alpha_n+\sigma)$. This minimum increases
strictly with $X$. This proves the gap, since
$196+24/[n(n+2)(n+10)]<198$. At $\kappa=0$ use $-A_*=\nu_*/8$.
\end{proof}

\subsection{Rounding in Frobenius norm and a distance bound}\label{sec:flow:coeff}
For $n\ge3$, controlling the rounding in the Frobenius norm of the whole family gives a bound in terms of $\sqrt X$. Theorem~\ref{thm:stab} assumes $\delta(T)\le1/100$, while \eqref{eq:Xbound} gives only $\delta(T)\le1/14$ for $\sqrt X\le1/14$.

\leannote{stronger}{\leandecl{coeffround} preserves anticommutation with any operator that anticommutes with all $P_i$. \leandecl{exists_cliffordFamily_of_defect_lt} gives the same bound for $d<1/2$.}
\begin{lemma}\label{lem:coeffround}
For symmetric matrices $P_i$ of the same size let
\[
 \mathcal D_{ij}=\tfrac12(P_iP_j+P_jP_i)-\delta_{ij}I,\qquad
 d=\left(\sum_{i,j}\|\mathcal D_{ij}\|_F^2\right)^{1/2}.
\]
If the Clifford defect $\mathcal D$ has norm $d\le1/5$, the procedure of
Lemma~\ref{lem:round} gives symmetric matrices $Q_i$ with
$Q_iQ_j+Q_jQ_i=2\delta_{ij}I$ and
\[
 \sum_i\|P_i-Q_i\|_F^2\le\frac{d^2}{2(1-2d)} .
\]
\end{lemma}

\begin{proof}
Use $d$ for the current norm of the defect and $d_0$ for its initial value.
Take $B=P_1$, $J=\operatorname{sign}B$ and let $L_i$ be the diagonal
part of $P_i$ in the sign splitting for $i>1$. The step replaces $B$ by $J$ and each $P_i$ with $i>1$ by $P_i-L_i$, which anticommutes with $J$. The next step treats the matrices $P_i-L_i$ in the same way. Put
$\lambda=\|\mathcal D_{11}\|_F^2+2\sum_{i>1}\|\mathcal D_{1i}\|_F^2$.
In an eigenbasis of $B$, the entries of $P_i$ in a same-sign block
are multiplied in $\mathcal D_{1i}$ by averages of eigenvalues of absolute
value at least $\sqrt{1-d}$. Hence
\[
 \|L_i\|_F^2\le\frac{\|\mathcal D_{1i}\|_F^2}{1-d},\qquad
 \|B-J\|_F^2\le\frac{\|\mathcal D_{11}\|_F^2}{(1+\sqrt{1-d})^2}.
\]
The squared cost of this step is at most $\lambda/[2(1-d)]$.

Only products of two diagonal or of two off-diagonal blocks are diagonal by blocks.
Project $\mathcal D_{ij}$ for $i,j>1$ onto the diagonal blocks and subtract
$(L_iL_j+L_jL_i)/2$. The result is the new defect. The Frobenius norm
of the array of the subtracted terms is at most $\sum_{i>1}\|L_i\|_F^2$.
Consequently the norm $d'$ of the new defect satisfies
\[
 d'\le\sqrt{d^2-\lambda}+\frac{\lambda}{2(1-d)},\qquad
 (d')^2\le d^2-\frac{1-2d}{1-d}\lambda .
\]
The first upper bound is at most $d$ because
$d-\sqrt{d^2-\lambda}\ge\lambda/(2d)\ge\lambda/[2(1-d)]$ for
$0<d\le1/2$. Since this bound and
$\sqrt{d^2-\lambda}$ are both at most $d$, their squares differ by at most
$2d\,\lambda/[2(1-d)]$. The case $d=0$ is exact.

Each step costs at most $(d^2-(d')^2)/[2(1-2d_0)]$ in squared norm.
As in Lemma~\ref{lem:round}, every later change to $P_i-L_i$ anticommutes with $J$. It is therefore off-diagonal in this splitting and Frobenius orthogonal to $L_i$. The squared costs add, and the bound telescopes.
\end{proof}

\leannote{route}{\leandecl{coarse} uses different intermediate constants. The dimension conclusion is in \leandecl{gap_proposition}, which applies \leandecl{allowed_of_X_le} with the ternary bound.}
\begin{lemma}\label{lem:coarse}
If $\|T\|_F^2=N$ and $u=\sqrt{X(T)}\le1/14$, then
$\dist_F(T,\On)\le4u$.
\end{lemma}

\begin{proof}
Proposition~\ref{prop:gap} gives $n\in\{5,8,14,26\}$. Since $\delta(T)\le u$ by \eqref{eq:Xbound}, the splitting of Section~\ref{sec:split} applies.
At a unit maximizer $e$ of $f_T$ write $T(e,e)=ae$ and let $A_e$ denote the tangent operator on $W=e^\perp=U\oplus V$, with eigenvalues near $1/2$ on $U$ and $-1$ on $V$.
By Lemma~\ref{lem:product}, $p=\dim U=2m\le16$ and $q=\dim V=m+1\le9$.
Put $A_0=\frac12 I_U\oplus(-I_V)$ and $G=F(T)-R$. Separate four sets of entries of $G$ by setting
\[
 \xi=|a^2-1|,\qquad \alpha=\sqrt6\|G_{eeWW}\|_F,\qquad
 \beta=2\|G_{eWWW}\|_F,\qquad \gamma=\sqrt6\|G_{UUVV}\|_F .
\]
The squares of the numerical factors count the orders of the index types. Thus
$\xi^2+\alpha^2+\beta^2+\gamma^2\le u^2$.
In the distance formula \eqref{eq:costcubic}, $\xi$ controls $a-1$, $\alpha$ and $\xi$ control $A_e-A_0$, and $\beta$ controls the three blocks $UUU,UVV,VVV$ making up $S$.
For the last term, the cost of rounding the pencil, all four quantities together bound the norm $d$ of the Clifford defect in Lemma~\ref{lem:coeffround}.
Since $n\le26$, the second component of $E(T)$ gives, for unit $x$,
\[
 \|T(x,\cdot)\|_F^2=\ip{M(T)x}x\le l+\sqrt6\,u
 \le 14+\sqrt6/14<3.77^2 .
\]

The three pairings give $3G_{eeWW}=2A_e^2+aA_e-I$. In the factorization of
$2A_e^2+A_e-I=3G_{eeWW}+(1-a)A_e$ the roots are $1/2$ and $-1$.
By Lemma~\ref{lem:split} each eigenvalue lies within $0.09$ of one root and hence at distance at least $1.5-0.09$ from the other. Since $a>0$ and $\xi\le1/14$,
\[
 a\ge\sqrt{13/14},\qquad |a-1|=\frac{\xi}{1+a}\le0.51\xi .
\]
Since $\|A_e\|_F\le3.77$, the factorization gives
\[
 \|A_e-A_0\|_F\le
 \frac{\sqrt{3/2}\,\alpha+0.51\cdot3.77\,\xi}{2.82}
 \le0.82\sqrt{\alpha^2+\xi^2}.
\]
In an eigenbasis, $G_{eWWW}$ multiplies each entry of $T$ with all three indices in $W$ by
the mean of the three eigenvalues. The absolute multipliers on
$UUU,UVV,VVV$ are at least $0.41,0.41,0.91$, respectively. If
$L,J,K$ denote the Frobenius norms of these three blocks, each for
one order of its index types, then
\[
 L^2+3J^2+K^2\le(1.22\beta)^2,\qquad K\le0.55\beta .
\]

\Needspace{8\baselineskip}
It remains to bound the Clifford defect $\mathcal D$ of the pencil
$P_i=P(v_i)$, with $(P_i)_{bc}=2T_{bci}/\sqrt3$ by \eqref{eq:pencil}.
Write $A_U,A_V$ for the blocks of $A_e$. For indices $b,c$ in $U$
and $i,j$ in $V$, the three pairings give
\begin{align*}
 3G_{bcij}={}&\tfrac32(\mathcal D_{ij})_{bc}+
          (A_U)_{bc}(A_V)_{ij}+\tfrac12\delta_{bc}\delta_{ij}\\
 &+\sum_{r\in U}T_{bcr}T_{ijr}
  +\sum_{v\in V}(T_{bcv}T_{ijv}+T_{biv}T_{cjv}+T_{bjv}T_{civ}),
\end{align*}
where sums use orthonormal basis indices. Summed over $U$, the two
pairings that join each of $b,c$ with one of $i,j$ give $\frac34(P_iP_j+P_jP_i)_{bc}$.

Polarization in Section~\ref{sec:split} gives $\|A_V\|_{\op}\le M_0\le1.04$,
so $\|A_V\|_F\le\sqrt q\,1.04$. With $q\le9$ and $p\le16$,
the terms $(A_U)_{bc}(A_V)_{ij}+\tfrac12\delta_{bc}\delta_{ij}$, which vanish for $A_U=I_U/2$ and $A_V=-I_V$, have norm at most
\[
 \|A_U-I_U/2\|_F\|A_V\|_F+\tfrac12\sqrt p\,\|A_V+I_V\|_F
 \le\sqrt{9(1.04)^2+16/4}\,\|A_e-A_0\|_F
 \le3.1\sqrt{\alpha^2+\xi^2}.
\]
The $UUV$ and $VVV$ blocks contribute at most $3.77K$, since the slice bound above gives operator norm at most $3.77$ for $v\mapsto T(\cdot,\cdot,v)$ from $V$ to $U\otimes U$.
Cauchy--Schwarz bounds the $r$ sum ($UUU$ against $UVV$) by $LJ$ and each remaining $v$ sum ($UVV$ against itself) by $J^2$.
Since $\beta\le u\le1/14$, the four contractions together cost at most
\[
 3.77K+LJ+2J^2\le 3.77K+L^2+3J^2
 \le (3.77\cdot0.55+1.22^2/14)\beta\le2.2\beta .
\]
Using $3\|G_{UUVV}\|_F=\sqrt{3/2}\,\gamma$ and Cauchy--Schwarz with $3/2+3.1^2+2.2^2=15.95$ gives
\[
 \tfrac32 d\le \sqrt{3/2}\,\gamma+
      3.1\sqrt{\alpha^2+\xi^2}+2.2\beta
 \le \sqrt{15.95}\,u\le4u .
\]
Thus $d\le8u/3\le4/21<1/5$. Lemma~\ref{lem:coeffround} gives an exact pencil with squared cost at most $d^2/[2(1-2d)]\le5d^2/6$.
Lemma~\ref{lem:normalform} turns it into $C\in\On$. In \eqref{eq:costcubic} the three placements of
the $UUV$ block give the factor $3(\sqrt3/2)^2=9/4$. Using $\alpha^2+\xi^2+\beta^2\le u^2$ for the first two terms gives
\[
 \|T-C\|_F^2\le
 (0.51^2+3\cdot0.82^2)(\alpha^2+\xi^2)
 +1.22^2\beta^2+\tfrac94\cdot\tfrac56(8u/3)^2
 \le16u^2 .
\]
\end{proof}

\subsection{The normal Hessian and a gradient inequality}\label{sec:flow:hessian}
\leannote{formal}{\leandecl{inner_hessianOperator_normal} and \leandecl{hasDerivAt_deriv_aFunction_along_line_normal}. Normal means orthogonal to the infinitesimal rotations of $C$.}
\begin{lemma}\label{lem:hessian}
Let $C\in\On$, put $B=kC$, and let $Y$ be normal to the orbit at $C$.
Then
\begin{equation}\label{eq:hessian}
 D^2 A_B[Y,Y]=\|Y\|_F^2+3k^2\|h(Y)\|^2
 \qquad (Y\perp T_C\On).
\end{equation}
\end{lemma}

\begin{proof}
An earlier AI-generated result of the author gives the Hessian at $B$
as $I+3k^2h^*h$ minus the orthogonal projection onto the orbit tangent
\cite[companion, Proposition~A.5(a)]{OwnCartanPlanes2026}. The constant
$c$ there, defined by $\|C(x,x)\|^2=c\|x\|^4$, is $1$ for the normalized Cartan cubic $C$, and the parameter
$\mu$ and trace map $\tau$ there are $k^2$ and $h$ in this notation.
Scaling by $k$ leaves the orbit tangent unchanged as a linear subspace,
so the projection vanishes on $Y$.
\end{proof}

\leannote{route}{\leandecl{lojasiewicz} bounds $\|DE_T T\|$ by expanding toward zero. The dimension step of Lemma~\ref{lem:product} gives $n\ge5$.}
\begin{lemma}\label{lem:lojasiewicz}
On the sphere $\|T\|_F^2=N$, let $\nabla_S$ denote the intrinsic
gradient. If $u=\sqrt{X(T)}\le1/14$, then
\[
 z=\dist_F(T,\On)\le u/2,\qquad \|\nabla_S X(T)\|_F\ge3u .
\]
\end{lemma}

\begin{proof}
Lemma~\ref{lem:coarse} puts $T$ within $4u$ of $\On$. At this distance the normal Hessian bound \eqref{eq:hessian} lets the linear term in $E(T)$ control the quadratic error.

Choose a nearest $C\in\On$ and put $Y=T-C$. Then $Y$ is normal
to the orbit. Differentiating \eqref{eq:ambient} twice at $C$, where
$E(C)=0$, gives
\[
 \|DE_C Y\|^2=\frac{2}{3k^2}D^2A_{kC}[Y,Y]
       \ge\frac{n+10}{3}z^2 ,
\]
by Lemma~\ref{lem:hessian}, since $D^2A_{kC}[Y,Y]\ge\|Y\|_F^2$ for $Y$
normal to the orbit.
The map $E$ is a polynomial of degree two. Its quadratic part
$Q(Y)=(F(Y),M(Y)/\sqrt6,0)$ satisfies $\|Q(Y)\|\le\sigma_0\|Y\|_F^2$ with
$\sigma_0=\sqrt{7/6}$, since both $F(Y)$ and $M(Y)$ have Frobenius norm at
most $\|Y\|_F^2$. Since $n\ge5$ by Proposition~\ref{prop:gap}, the expansion gives $u=\|E(T)\|=\|DE_C Y+Q(Y)\|\ge(\sqrt5-\sigma_0 z)z$. Starting with
$z\le4u\le2/7$ gives
$z\le u/(\sqrt5-2\sigma_0/7)<0.04$. Substituting once more gives $u\ge2z$.

Since $T$ and $T-Y$ both have squared norm $N$, $\ip TY=z^2/2$.
The tangent projection of $Y$ at $T$ is $w=Y-z^2 T/(2N)$.
The expansion $0=E(T-Y)=E(T)-DE_TY+Q(Y)$ at $T$ gives $DE_TY=E(T)+Q(Y)$.
Along $tT$ the right side of \eqref{eq:ambient} is
$\tfrac43 t^4 A_4(T)-\tfrac{n+10}{6}t^2N$ plus a constant.
Its derivative at $t=1$ is $4X(T)$ by \eqref{eq:setup:X}, giving
$\ip{E(T)}{DE_T T}=2X(T)$. Therefore
\[
 \tfrac12\ip{\nabla_S X}w=\ip{E(T)}{DE_T w}
 \ge u^2-(\sigma_0+u/N)uz^2\ge\tfrac{13}{14}u^2 ,
\]
using $\sigma_0+u/N\le4$ and $4uz^2\le u^3\le u^2/14$.
Since $\|w\|_F\le z\le u/2$, the asserted bound follows, including
the case $u=0$.
\end{proof}

\Needspace{18\baselineskip}
\subsection{Shape, strength and convergence to the orbit}\label{sec:flow:shape}
\leannote{route}{\leandecl{existsUnique_solves} uses an inward-pointing ball for global existence. Nonvanishing is \leandecl{CubicRigidity.Solves.ne_zero}. The equations in $\tau$ are \leandecl{Solves.hasDerivWithinAt_shape_tau}, \leandecl{Solves.hasDerivWithinAt_X_tau} and \leandecl{Solves.hasDerivWithinAt_strengthSq_tau}. The bounds and time limit are \leandecl{Solves.le_strengthSq}, \leandecl{Solves.strengthSq_le} and \leandecl{Solves.tendsto_flowTime_atTop}.}
\begin{lemma}\label{lem:shape}
Let $\kappa_0\ne0$. The equation $\dot\kappa=-\nabla A(\kappa)$ has
exactly one solution $\kappa$ with $\kappa(0)=\kappa_0$ on the forward
half-line $s\ge0$, and it never vanishes.
Write $\kappa=\rho\hat\kappa$ with $\rho>0$ and $\|\hat\kappa\|_F^2=N$. Put
$d\tau/ds=\rho^2$, $\tau(0)=0$, and denote differentiation with
respect to $\tau$ by a prime. Along the trajectory write
$X(\tau)=X(\kappa(s(\tau)))=X(\hat\kappa(\tau))$. Then
\begin{equation}\label{eq:shape}
 \hat\kappa'=-\tfrac34\nabla_S X,\qquad
 X'=-\tfrac34\|\nabla_S X\|_F^2,\qquad
 (\rho^2)'=1-(k^{-2}+6X/N)\rho^2 ,
\end{equation}
$\rho^2$ is bounded above and away from zero for all positive time,
and both time variables run to infinity.
\end{lemma}
In the rescaled time $\tau$ the shape $\hat\kappa$ evolves independently of $\rho$. The strength is $N\rho^2$.

\begin{proof}
Since $\nabla A_4$ is homogeneous of degree three, the tangent projection of $\dot\kappa$ is $-\rho^3\nabla_SA_4(\hat\kappa)$. By \eqref{eq:setup:X}, $A_4(\hat\kappa)=\tfrac34X+N/(8k^2)$.
The tangent projection of
$\dot\kappa=\frac12\kappa-\nabla A_4(\kappa)$ and the radial identity
$\ip{\nabla A_4(\hat\kappa)}{\hat\kappa}=4 A_4(\hat\kappa)$ give \eqref{eq:shape}.
The vector field is polynomial, so a solution exists on a maximal
interval and is unique there. Since $0$ is a rest point, a solution
starting at $\kappa_0\ne0$ never vanishes. By the second equation $X$ is
nonincreasing. In the infrared time $s$, $\sigma=\rho^{-2}$ satisfies the
linear equation $d\sigma/ds=k^{-2}+6X/N-\sigma$, whose forcing term lies
between $k^{-2}$ and $k^{-2}+6X(\kappa_0)/N$. Hence $\sigma$ stays between
$\min(\sigma(0),k^{-2})$ and $\max(\sigma(0),k^{-2}+6X(\kappa_0)/N)$, which
bounds $\rho^2$ above and away from zero. A bounded solution continues to
all $s\ge0$, and both time variables run to infinity.
\end{proof}

\leannote{route}{\leandecl{basin}, \leandecl{existsUnique_basin}: the dimension step of Lemma~\ref{lem:product}, instead of Adams's theorem.}
\begin{theorem}\label{thm:basin}
Let $\kappa_0\ne0$ with $X(\kappa_0)\le b_0^2$, and let $\kappa$ be the
unique solution on the forward half-line with $\kappa(0)=\kappa_0$, in the
notation of Lemma~\ref{lem:shape}. Then $n\in\{5,8,14,26\}$, the shape
stays in the set $X\le b_0^2$, and
\[
 X(\tau)\le X(0)e^{-27\tau/4},\qquad
 \int_{\tau}^{\infty}\|\hat\kappa'(v)\|_F\,dv\le\tfrac23\sqrt{X(\tau)} .
\]
The shape $\hat\kappa$ converges to a single point $C\in\On$, $\rho^2\to k^2$,
and $\kappa$ converges to $kC$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:gap} gives $n\in\{5,8,14,26\}$, and
\eqref{eq:shape} keeps $X$ at most its initial value $X(0)\le b_0^2=1/196$.
Hence $\sqrt X\le1/14$ and Lemma~\ref{lem:lojasiewicz} gives $\|\nabla_S X\|_F\ge3\sqrt X$.
Substituting in $X'=-\tfrac34\|\nabla_S X\|_F^2$ gives $X'\le-27X/4$ and, where $X>0$,
$-(\sqrt X)'\ge3\|\hat\kappa'\|_F/2$. At $X=0$ the shape is stationary
by minimality and uniqueness. Integrating gives both estimates.
Finite length gives a limit $C$, and $X(C)=0$ gives $C\in\On$.

For the scale, the last equation of \eqref{eq:shape} reads
\[
 (\rho^2-k^2)'=-(k^{-2}+6X/N)(\rho^2-k^2)-6k^2X/N .
\]
The damping is bounded below by $k^{-2}$ and the forcing tends to zero.
Variation of constants gives $\rho^2\to k^2$ and hence $\kappa\to kC$.
\end{proof}
For $\kappa_0\ne0$, the bound $A(\kappa_0)-A_*\le g_n(b_0^2)$ implies the hypothesis $X(\kappa_0)\le b_0^2$, since $A(\kappa_0)-A_*\ge g_n(X(\kappa_0))$ and $g_n$ is strictly increasing.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The lower bound $A\ge A_*$ and its equality case are Lemma~\ref{lem:squares}. For
$\kappa_0\ne0$, Lemma~\ref{lem:shape} gives the unique solution on the
forward half-line and shows that it never vanishes. Along it
$X=\|E(\hat\kappa)\|^2\ge0$, and $X$ is nonincreasing by \eqref{eq:shape}. The gap for $n\notin\{5,8,14,26\}$ is
Proposition~\ref{prop:gap}. If $X(\kappa_0)\le b_0^2$, then
Theorem~\ref{thm:basin} gives $n\in\{5,8,14,26\}$, convergence to a single
point of $k\On$ and $\operatorname{length}(\hat\kappa)\le\tfrac23\sqrt{X(\kappa_0)}$,
and Lemma~\ref{lem:lojasiewicz} gives
$\dist_F(\hat\kappa_0,\On)\le\tfrac12\sqrt{X(\kappa_0)}$.
\end{proof}

\begin{example}\label{ex:reducible:flow}
For $n\ge2$, let $Y$ be the tensor of $f_n$ in Example~\ref{ex:reducible}.
Its slices are $Y_s=\operatorname{diag}(1,-1,\dots,-1)$ on the axis
and $Y_j=-(E_{sj}+E_{js})$ for the other coordinates. They give
\begin{gather*}
 M=\operatorname{diag}(n,2,\dots,2),\qquad \tr M^2=n^2+4n-4,\qquad \mathcal P=2-n,\\
 A_4=\tfrac18(3n^2+8n-4),
\end{gather*}
\begin{equation}\label{eq:reducible:X}
 X(Y)=\frac{n(n+2)(n-2)^2(3n^2+17n-10)}{24(3n-2)^2}.
\end{equation}
Thus $X(Y)=0$ at $n=2$ and $X(Y)=85/98=170/196$ at $n=3$.
At $\kappa=Y$ the rates of the entries with indices $sss$ and $sjj$ are
$p=(n-7)/2$ and $q=-(n+3)/2$ by the calculation for $f_n$ in
Proposition~\ref{prop:round-flow}. They agree exactly at $n=2$.
\end{example}

\begin{remark}[Rates and scope]\label{rem:rates}
The threshold on $X$ is sufficient. Its optimality does not follow
from the sharp dimension gap. Attraction cannot be global. For example,
the normalized diagonal cubic proportional to $\sum_i x_i^3$ has
constant shape, since both cubic terms in its flow equation are
proportional to it. Its trace vector is nonzero.
\end{remark}

\leannote{route}{\leandecl{rates} uses the dimension step of Lemma~\ref{lem:product} and the time variable $s-\log\rho^2(s)$ in the linearized equation.}
\begin{corollary}\label{cor:rates}
Let $\kappa_0\ne0$ with $0<X(\kappa_0)\le1/196$. Along the solution from
$\kappa_0$, in infrared time $X(\kappa(s))\sim c\,e^{-2\lambda s}$ for some $c>0$ and
$\lambda\in\{1,(3n+14)/(n+10)\}$.
\end{corollary}

\begin{proof}
Set $y=k\hat\kappa$ and $\theta=\tau/k^2$. Then $dy/d\theta$ is the negative
tangent gradient of $A$ on the sphere of radius $k\sqrt N$.
In the equation for $\rho^2-k^2$ in the proof of Theorem~\ref{thm:basin},
the damping is at least $k^{-2}$ and the forcing $-6k^2X/N$ decays exponentially.
Variation of constants gives exponential decay in $\tau$, hence also
in $s$ by the lower bound on $\rho^2$. Thus $\theta-s$ has a finite limit.

Write $w=y-kC$ and $H=\Hess A(kC)$. By \eqref{eq:hessian} and invariance,
$H$ vanishes on the orbit tangent and is $I+3k^2h^*h$ on its normal.
Since $hh^*=\tfrac{n+2}3I$ and $h$ kills the orbit tangent, the eigenvalues
are $0$, $1$ and $1+k^2(n+2)=(3n+14)/(n+10)$, as in earlier work of the
author \cite[companion, Proposition~A.5(a)]{OwnCartanPlanes2026}.
The radial vector $kC$ is normal to the orbit and has zero trace vector, so it has
eigenvalue $1$. Its component in $w$ is $O(\|w\|_F^2)$ since
$2\ip{w}{kC}=-\|w\|_F^2$. Projecting the expansion of the ambient gradient
to the sphere therefore gives
\[
 \frac{dw}{d\theta}=-Hw+O(\|w\|_F^2).
\]
By Theorem~\ref{thm:basin}, the remaining length bounds $\|w\|_F$ by $\tfrac23 k\sqrt{X(\tau)}$, which decays exponentially.
Uniqueness keeps $w$ nonzero at finite time since $X(\kappa_0)>0$.

Let $v=w/\|w\|_F$ and $r=\ip{Hv}v$. Differentiation gives
\[
 \frac{dr}{d\theta}=-2\|(H-rI)v\|_F^2+O(\|w\|_F),\qquad
 \frac{d}{d\theta}\log\|w\|_F=-r+O(\|w\|_F).
\]
The first equation has integrable error and $r$ is bounded. Thus $r$
converges and the squared residual $\|(H-rI)v\|_F^2$ is integrable. Along a subsequence
the residual vanishes in the limit, so $\lim r$ is an eigenvalue $\lambda$.
Write $v=v_\lambda+v_\perp$ in the corresponding eigenspace and its orthogonal complement.
For $r$ near $\lambda$, all other eigenvalues stay a fixed distance from $r$.
Thus $\|v_\perp\|_F^2$ is bounded by a constant times the squared residual.
Since $r-\lambda=\ip{(H-\lambda I)v_\perp}{v_\perp}$, the same bound holds for $|r-\lambda|$,
so this too is integrable. Integrating the second equation gives
$\|w\|_F\sim c_1 e^{-\lambda\theta}$ with $c_1>0$, excluding $\lambda=0$.
By \eqref{eq:ambient} and Taylor expansion,
$X\sim 2\lambda\|w\|_F^2/(3k^4)$. Since $\theta-s$ has a finite limit,
this gives the claimed equivalent in $s$.
\end{proof}
 \section{Discussion}\label{sec:discussion}
\paragraph{Sharp constants.}
By Remark~\ref{rem:constant}, the best constant in the rigidity
estimate \eqref{eq:A} satisfies $1/100\le c_{\mathrm{opt}}\le1/14$.
What is its value?
For $n\ge4$ outside the four Cartan dimensions, Theorem~\ref{thm:gap}
gives $\delta_*(n)=\min_{T\ne0}\delta(T)>1/14$. What are the values
of $\delta_*(n)$ and of $\liminf_{n\to\infty}\delta_*(n)$?
\paragraph{Excess of the peak alone.} The deviation $\delta$ controls the
energy on both sides of the averaging bound. Corollary~\ref{cor:onesided}
gives $\delta\le(D-1)\eta$, where $\eta$ is the relative excess of the
peak alone and $D=n(n+1)/2$. Outside the Cartan dimensions, for $n\ge3$,
the gap $\delta\ge1/14$ of Theorem~\ref{thm:A} gives $\eta\ge1/[14(D-1)]$.
This lower bound tends to zero as $n$ grows. It leaves undecided whether the peak alone stays
a fixed fraction above the bound, uniformly in the number of fields.
\[
  \inf_{\substack{n\ge3\\n\notin\{5,8,14,26\}}}\ \min_{T\ne0}\Bigl(\max_{\abs{x}=1}\tfrac{n(n+2)\norm{T(x,x)}^2}{2\norm{T}_F^2}-1\Bigr)>0\ ?
\]
For $n=4$, Tkachev \cite[Remark~6.6]{Tkachev2026} asks for the
minimum of $\|T\|_\sigma^2/\|T\|_F^2$. Since $\delta_*(4)>1/14$, Corollary~\ref{cor:onesided}, with $D=10$,
puts $\eta$ above $1/126$. By Remark~\ref{rem:banach} the ratio is $(1+\eta)/12$, hence above $127/1512$, while the cubic
$s^3-3s\abs{y}^2$ gives $1/10$.
\paragraph{Beyond one loop and real couplings.}
For two
fields $\operatorname{Re}z^3$ also attains the averaging bound
(Remark~\ref{rem:binary}). The argument for convergence in Theorem~\ref{thm:B}
uses the one-loop equation near four dimensions. It does not settle the
question of convergence in three dimensions.
Complex couplings and higher loops are not treated.
 \appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Formalization}\label{app:formalization}
{\emergencystretch=5em The accompanying Lean development (\leanrepo) uses Lean~4.36.0 \cite{deMouraUllrich2021} and Mathlib \cite{Mathlib2020} at commit \texttt{fc4f59e577fe}.
The three compared proofs and the declarations listed in
\texttt{docs/PAPER-COVERAGE.tsv}
use at most \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Most margin notes omit the namespace \texttt{CubicRigidity} for
library names and \texttt{Challenge.CartanRigidity} for compared names.\par}

A margin note gives the formal coverage of the adjacent statement.
``Formalized'' means that the Lean statement is the printed one, clause by clause;
``stronger'', that it has weaker hypotheses or a stronger conclusion;
``different route'', that the formal proof departs from the printed one at the step named;
``in part'', that the clauses named are proved. ``Compared'' marks the three statements
of the separate statement file described below. ``Different form in Lean'' marks a statement
proved for an object that no declaration identifies with the printed one, and
``Not formalized'' marks only the quoted theorem of Adams.
For definitions, examples and remarks, the coverage table
\texttt{docs/PAPER-COVERAGE.tsv} gives the declarations and the limits of their scope.

\subsection*{Compared statements}
A separate statement file, whose definitions use Mathlib only, states three
theorems, and the development proves them with exactly these types.
They are \texttt{theorem\_A} (Theorem~\ref{thm:A}, with $c=1/100$ and a
minimizer of $\delta$ in each dimension $n\ge3$ that is not a Cartan dimension), \texttt{theorem\_B}
(Theorem~\ref{thm:B}) and \texttt{tolerant\_hurwitz}
(Theorem~\ref{thm:tolerant}, with the dimension conclusion for
$\varepsilon\le31/169$ or $\varepsilon<1/d$). The statement file defines the Cartan orbit as the orbit of
$\sqrt6\,\operatorname{Re}\tr(X^{\circ3})$ on traceless Hermitian
$3\times3$ matrices over $\R$, $\C$, $\HH$ and $\OO$ with the trace metric,
and the development proves that it is the orbit used in the proofs.

\subsection*{The dimension step without Adams's theorem}
The printed dimension arguments in Lemma~\ref{lem:product} and
Theorem~\ref{thm:tolerant} use the theorem of Bott and Milnor, which also follows from Adams's theorem
(Theorem~\ref{thm:setup:adams}). The
development uses neither theorem. It works with $P$ before the projection in Lemma~\ref{lem:product}, since the error bound after projection reaches $5/9$, above the threshold $31/169$ below.

Under the hypotheses of Section~\ref{sec:split}, let $x\in U$ be a unit vector.
Averaging $f_T(10e\pm x)\le101^{3/2}a$ at the maximizer $e$ gives
$1000a+30\ip{Ax}x\le101^{3/2}a$, so $0.41\le\ip{Ax}x\le0.502a$ by Lemma~\ref{lem:split}.
Put $g(x)=(2/\sqrt3)\operatorname{proj}_V T(x,x)$, so $\ip{g(x)}v=\ip{P(v)x}x$.
Using $a^2\le1+\delta$ and $\|\operatorname{proj}_U T(x,x)\|\le2.5\delta$ from \eqref{eq:blocks} gives
\[
 0.835<\|g(x)\|^2
 =\tfrac43\big(\|T(x,x)\|^2-\ip{Ax}x^2-\|\operatorname{proj}_U T(x,x)\|^2\big)<1.205 .
\]
For an orthonormal basis $(v_i)$ of $V$ this is a bound on the sum in \eqref{eq:two}.

To pass to $\|P(v)x\|^2$, minimize it over unit pairs $(v,x)$.
Since $P(v)$ is symmetric, one can take $P(v)x=\lambda x$ at a minimum, with $\lambda\ne0$ by \eqref{eq:two}.
Varying $v$ in a tangent direction $z\perp v$ gives
$0=\ip{P(v)x}{P(z)x}=\lambda\ip{g(x)}z$.
Thus $g(x)=\lambda v$ and the minimum is $\|g(x)\|^2>0.835$.
At a maximum one can again take an eigenvector, so $\lambda^2=\ip{g(x)}v^2<1.205$.
Since $0.69\cdot1.205=0.83145$, these estimates give the bounds used in \leandecl{sharpPencilRule},
\[
 0.69\cdot1.205\,\|v\|^2\|x\|^2\le\|P(v)x\|^2
 \le1.205\,\|v\|^2\|x\|^2\qquad(v\in V,\ x\in U).
\]
For a symmetric pencil on $\R^{2m}$ with $m+1$ parameters, $m>0$, and
squared-length bounds $0.69B$ and $B$ on unit pairs, $B>0$, \texttt{pencil\_dim} replaces up to
five matrices of the pencil in turn by their signs $J_1,\dots,J_5$, which anticommute and
with which the matrices not yet replaced anticommute. For the remaining pencil the one-step estimate in the proof of Lemma~\ref{lem:round} replaces squared-length bounds $a,B$ by $a-(B-a)^2/(4a),B$. The ratio $a/B$ starts at $0.69$. Rounding down at each step gives successive lower bounds of $0.65$, $0.60$, $0.53$, $0.42$ and $0.21$. Thus each nonzero parameter of the remaining pencil gives an injective matrix. For $m\ge3$, the products $J_2J_3$ and
$J_2J_4$ are anticommuting complex structures on the $m$-dimensional
positive eigenspace of $J_1$. Thus $4\mid m$ by quaternionic dimension, so $m=4$ or $m\ge8$.

For $m\ge5$, every remaining matrix anticommutes with each $J_i$, so it commutes with $J_1J_2J_3J_4$ and anticommutes with $J_5$.
It therefore exchanges the two sign spaces of $J_5$ inside the $m$-dimensional positive eigenspace of $J_1J_2J_3J_4$.
The lower bound makes the matrix at each nonzero parameter injective, so both sign spaces are nonzero.
Fix a nonzero vector in either one. Evaluating the remaining pencil at this vector embeds $\R^{m-4}$ in the other, since no nonzero parameter can send that vector to zero.
Hence $2(m-4)\le m$ and $m=8$.

In Theorem~\ref{thm:tolerant} the same argument applies to the
pencil of block matrices in the proof, with $\operatorname{diag}(I,-I)$ adjoined. The ratio condition
$(1-\varepsilon)/(1+\varepsilon)\ge0.69$ gives $\varepsilon\le31/169$,
whereas the printed argument covers every $\varepsilon<1$. For
$31/169<\varepsilon<1$ with $\varepsilon\ge1/d$ the dimension clause is not formalized.

\subsection*{Code from other developments}
The two direct dependencies are earlier AI-generated work of the author
under the Apache License~2.0. Palomar, whose entry numbers are given, is a registry of Lean packages. The formalization of
\emph{On the planes of Cartan's cubics and the missing seven},
cartan-cubic-planes version~1.0.2 (Lean sources of version~1.0.0, Palomar
entry PALOMAR-2026-11-27-000073), supplies symmetric cubics with the
Frobenius metric, the four Cartan cubics, the classification of Cartan and
Tkachev, and the one-loop potential, gradient and Hessian. The statement
file reproduces its complex and Hermitian matrix definitions and adapts its
quaternion conjugation instance. Its octonion definitions follow the
formalization albert-sequential-measurements. The formalization of
\emph{At most four mutually unbiased bases in quaternionic dimension three},
quaternionic-mub-bound version~1.0.0 (Palomar entry
PALOMAR-2026-12-10-000057), supplies the bound in
Corollary~\ref{cor:fiveplanes}.

The unital form of Hurwitz's theorem uses the classification of
composition algebras from albert-sequential-measurements (Palomar entry
PALOMAR-2026-11-27-000005), whose Cayley--Dickson conventions
cartan-cubic-planes follows and which adapted the classification from
composition-algebras (Palomar entry PALOMAR-2026-08-29-000018). Banach's
theorem and the degree-four bound quoted from
Blekherman are proved in the development.

\Needspace{9\baselineskip}

\Needspace{11\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{2}{24 December 2026} Section~\ref{sec:setup:flow} spells out the contraction identity of Jack, Osborn and Steudtner for a single coupling, and Section~\ref{sec:floor:peak} cites Blekherman's bounds on the mean for the first inequality of Corollary~\ref{cor:onesided}.
Expanded the spectral estimate in Lemma~\ref{lem:split}, the rescaling in Proposition~\ref{prop:gap} and the sharper pencil bounds used in the formal proof of Lemma~\ref{lem:product} (Appendix~\ref{app:formalization}).

\PFversion{1}{16 December 2026} First public version.
\par\endgroup
\end{document}